\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{xcolor,lmodern,microtype,amsmath,amssymb,amsthm}
\usepackage{tikz}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=black,citecolor=magenta,urlcolor=black]{hyperref}
\newtheorem{thm}{Theorem}[section]
\newtheorem{defn}[thm]{Definition}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{question}[thm]{Question}

\newtheorem{introthm}{Theorem}

\title{Free transport and large submatrices of quantum rotations}
\author{Banica, Claude and ChatGPT}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We show that a fixed positive fraction of the entries of a free orthogonal or unitary matrix can generate a free group factor. In fact we obtain semicircular and circular models at the $C^*$-level whenever each row and column contains at most $10^{-7}N$ selected entries. We study uniform approximation of the rescaled orthogonal entries by free semicircular generators, testing polynomials of bounded degree with semicircular $L^2$-norm at most one. For a square of side $k$ and fixed $m\geq1$ the error in operator norm through degree $2m$ or $2m+1$ tends to zero exactly when $k=o(N^{1/m})$. On the full diagonal the quartic error tends to zero and the error through degree $6$ tends to $2$. Our method is a free transport construction using operator norms of the cumulants, which allows any prescribed subfamily to stay fixed. Conversely the entries of an $a\times b$ rectangle with $a+b>N$ do not have maximal free entropy dimension. We also obtain results for mixed $q$-Gaussians, corners of free Grassmannians and Fourier coefficients of quantum reflection groups.
\end{abstract}
\begingroup
\color{magenta}\hypersetup{linkcolor=magenta}
\setlength{\parskip}{0pt}\addtolength{\baselineskip}{1pt}
\renewcommand{\addvspace}[1]{}
\tableofcontents
\endgroup

\section*{Introduction}
\phantomsection\addcontentsline{toc}{section}{Introduction}

How much of a free orthogonal matrix can we keep and still obtain a free group factor? Let $u=(u_{ij})$ be the fundamental matrix of $O_N^+$ and look at the square
\[
 \sqrt N\begin{pmatrix}
 u_{11}&\ldots&u_{1k}\\
 \vdots&&\vdots\\
 u_{k1}&\ldots&u_{kk}
 \end{pmatrix}.
\]
For fixed $k$ the entries converge to free standard semicirculars \cite{int}, with strong convergence by Brannan \cite{bra}. At the other extreme, for $k=N\geq3$ the von Neumann algebra is strongly $1$-bounded by Brannan and Vergnioux \cite{bv}.

Can $k^2$ free semicirculars generate the same algebra at fixed $N$, with $k$ proportional to $N$?

More generally, mark $d$ positions $E$ and let $A$ be their zero-one matrix. Put
\[
 D=\max\left(\max_i\sum_j A_{ij},\max_j\sum_i A_{ij}\right),
 \qquad R=Tr((AA^t)^2).
\]
Thus $D$ is the largest number of marks on a row or column, and $R$ counts the marked rectangles, with ordered rows and columns and repetitions allowed. For a square $D=k$ and $R=k^4$.

The condition in \cite{sparse} was $R\leq cN^2$. For a square this allows $k$ of order $\sqrt N$. Even with the best choice of positions we can take at most $\sqrt c\,N^{3/2}$ entries under this condition, since $d^2\leq NR$. Question 11.5 of \cite{sparse} asks whether we can keep a fixed positive fraction of the entries. Our answer is yes.

We use the Haar representations and write $v$ for the fundamental matrix of $U_N^+$. Let $\mathcal S_d$ be the $C^*$-algebra generated by $d$ free standard semicirculars with faithful trace, and $F_d$ the free group on $d$ generators. All identifications preserve the traces.

\begin{introthm}
Let $E\subset\{1,\ldots,N\}^2$ be nonempty with at most $10^{-7}N$ positions in each row and column. With $d=|E|$ we have
\[
 \begin{split}
 C^*(u_e\mid e\in E)&\simeq\mathcal S_d,\qquad
 C^*(v_e\mid e\in E)\simeq\mathcal S_{2d},\\
 W^*(u_e\mid e\in E)&\simeq L(F_d),\qquad
 W^*(v_e\mid e\in E)\simeq L(F_{2d}),\\
 W^*(u_eu_f\mid e,f\in E)&\simeq W^*(v_e^*v_f\mid e,f\in E)\simeq L(F_{2d-1}).
 \end{split}
\]
For any ordering of $E$ the $C^*$-isomorphisms can respect all initial segments, using semicircular and circular generators respectively.
\end{introthm}

Taking $[10^{-7}N]$ cyclic diagonals gives $N[10^{-7}N]$ entries. For an $a\times b$ rectangle the change in the sufficient condition is
\[
 ab\leq10^{-9}N\qquad\longrightarrow\qquad\max(a,b)\leq10^{-7}N .
\]
On a single row the radial correction of \cite{sparse} goes much further at the von Neumann algebra level. Our interest here is in letting both sides of the rectangle grow.

The linear growth cannot go beyond $a+b\leq N$ with generators of this type. Indeed let $x$ be the block of $u$ on a larger rectangle. The matrix $1_a-xx^t$ of polynomials in the entries has a kernel, by orthogonality of the rows. By Mai, Speicher and Yin \cite{msy} the entries cannot then have maximal free entropy dimension, while the generators in Theorem A have finite free Fisher information.

How close are the old and new generators? Set $X_e=\sqrt N\,u_e$ and put
\[
 \varepsilon_r(E)=\inf_S\ \sup_{\deg P\leq r,\ \|P(S)\|_2\leq1}
                  \|P(X)-P(S)\|.
\]
Here $S$ runs through the free standard semicircular families generating $C^*(X)$, with $\inf\emptyset=+\infty$. We normalize the noncommutative polynomials $P$ using $\|x\|_2=\tau(x^*x)^{1/2}$ and measure the error in operator norm.

\begin{introthm}
For any nonempty set $E$ of positions of $O_N^+$ with $D\leq10^{-7}N$ we have
\[
 \varepsilon_2(E)\asymp\frac DN,\qquad
 \varepsilon_4(E)\asymp\frac{\sqrt R}N
\]
with absolute constants. For arbitrary nonempty $E=E_N$ and fixed $m\geq2$ we have
\[
 \varepsilon_{2m}(E)\to0\quad\Longleftrightarrow\quad\varepsilon_{2m+1}(E)\to0
 \quad\Longleftrightarrow\quad d^{m-2}R=o(N^2)
\]
as $N\to\infty$. For a square of side $k$ with $k/N^{1/m}\to t<\infty$ the error $\varepsilon_{2m}(E)$ tends to $\sqrt2\,t^m$.
\end{introthm}

For a square of side $[\sqrt N]$ the quadratic error tends to zero and the quartic error tends to $\sqrt2$. On the full diagonal the quartic error tends to zero, but already in degree $6$ the error tends to $2$.

Our starting point is the free monotone transport of Alice Guionnet and Dimitri Shlyakhtenko \cite{gs}. They construct a change of generators starting from a small perturbation of a quadratic potential. For a quantum group the integration formula gives us moments. How can we do the transport starting from these data?

In \cite{sparse} the smallness condition involves the Euclidean norms of the free cumulants. Here we write the $n$ indices of $K_n$ on a circle and cut them into $2$ nonempty intervals, one indexing the rows of a matrix and the other its columns. Let $\gamma(K_n)$ be the largest operator norm obtained in this way, and put
\[
 M(K)=\sum_{n\geq3}16^{n-2}\gamma(K_n).
\]
We can start with formal cumulants. We write $\mathcal S_I=C^*(S_i\mid i\in I)$, with $S$ a free standard semicircular family.

\begin{introthm}
Let $I$ be finite or countable. Suppose the tensors $K_n$ on $I$ are cyclic and conjugated by reversal, with $K_1=0$, $K_2(i,j)=\delta_{ij}$ and $M(K)\leq1/400$. They are the free cumulants of self-adjoint generators $X_i$ of $\mathcal S_I$ satisfying
\[
 \left\|\sum_i x_i(X_i-S_i)\right\|\leq800 M(K)\|x\|_2
\]
for every finitely supported $x$. For each $J\subset I$ we have
\[
 C^*(X)\simeq C^*(X_j\mid j\in J)*\mathcal S_{I-J}
\]
by a reduced free product identification fixing the first factor pointwise. In finite dimension we can intertwine all orthogonal quantum symmetries preserving the $2$ coordinate subspaces.
\end{introthm}

For example, consider the mixed $q$-Gaussians of Bozejko and Speicher \cite{bs} and Speicher \cite{spe}, with a real symmetric matrix $Q=(q_{ij})$ giving the weights of the crossings. We obtain the semicircular algebra as soon as
\[
 \sup_i\left(\sum_j|q_{ij}|^2\right)^{1/2}\leq10^{-6}.
\]
For constant $q$ in dimension $d$ this means $|q|\sqrt d\leq10^{-6}$. On $\mathbb Z$ we can take $q_{ij}=\varepsilon/(1+|i-j|)$ with $\varepsilon>0$ small, and the change of variables commutes with the shift.

Let us return to our $a\times b$ rectangle. What happens if we keep only the Gram matrix of its rows? This matrix appears in the question about radial corrections at the end of \cite{sparse}. It is the upper left corner of the projection onto the first $b$ columns. We can study this corner even when $b=N/2$.

\begin{introthm}
Take $G_N^+=O_N^+$ or $U_N^+$ with fundamental matrix $w$. For $1\leq a\leq N$, $1\leq b<N$ put $h=\min(b,N-b)$ and
\[
 p_{ij}=\sum_{l=1}^b w_{il}w_{jl}^*,\qquad C=W^*(p_{ij}\mid i,j\leq a),\qquad
 B=W^*(w_{il}\mid i\leq a,\ l\leq b).
\]
For $a\leq ch$ with $c>0$ absolute, $C^*(p_{ij}\mid i,j\leq a)\simeq\mathcal S_{a^2}$ and $C\simeq L(F_{a^2})$. For $h\geq400$ and $a\geq2$ the first $2\times2$ corner gives spectral gap in $L^\infty(G_N^+)$ and all inclusions
\[
 C\subset B^{G_b^+}\subset B\subset L^\infty(G_N^+)
\]
are irreducible of infinite index, with $G_b^+$ acting by column rotations.
\end{introthm}

By the same rank argument, for $a>h$ the coordinates of the corner do not have maximal free entropy dimension. Thus the condition $a\leq ch$ is optimal up to the constant, for generators of our type.

For the quantum permutation group the entries are projections. After a Fourier change of basis we can select a family of order $N$ generating a circular algebra. The same holds for all the quantum reflection groups. This is the range of the method, since for a square of $k^2$ frequencies the third cumulant has cut norm at least $(k-1)\sqrt{N-1}/(N-2)$.

The paper is organized as follows. In Sections 1-4 we construct the transport, using cuts, Appell polynomials, conjugate variables and a flow. Section 5 is on symmetries and infinite families, and Section 6 on mixed Gaussians. In Sections 7-9 we study submatrices of free rotations, with positive density and polynomial approximation. Sections 10-12 are on projective coefficients, Grassmannians and quantum reflection groups.

\section{Free transport}

Take a real random variable $X$ having a strictly positive continuous density on an interval. With $F$ its distribution function, $F(X)$ is uniform on $[0,1]$. If $G$ is the distribution function of a standard Gaussian, we can therefore pass from $X$ to a Gaussian $Y$ and back by
\[
 Y=G^{-1}(F(X)),\qquad X=F^{-1}(G(Y)).
\]
In several variables one can proceed successively by conditioning. One can also look for a single change of variables given by the gradient of a convex function.

In free probability the second point of view led Guionnet and Shlyakhtenko \cite{gs} to the following problem. For self-adjoint indeterminates write
\[
 \partial_i X_w=\sum_{w=uiv}X_u\otimes X_v,\qquad
 D_i X_w=\sum_{w=uiv}X_v X_u .
\]
These are the free difference quotient and the cyclic derivative. For a law $\tau$ the conjugate variables of Voiculescu \cite{voi} satisfy
\[
 \tau(\xi_i P)=(\tau\otimes\tau)(\partial_iP).
\]
For a finite or countable set $I$ let $S=(S_i)_{i\in I}$ be a free standard semicircular family. Pairing the first letter with its partner in the Wick formula gives $\xi_i=S_i$. We write $\mathcal S_I=C^*(S_i\mid i\in I)$, with the faithful trace, and $\mathcal S_d$ when $|I|=d$.

For a Gibbs law with potential $V=\frac12\sum_i X_i^2+W$ we want $\xi_i=X_i+D_iW$. We look for $Y=S+Dg(S)$ and put $A=(\partial_jY_i)_{ij}$, using the opposite algebra on the second leg for multiplication of biprocesses. The chain rule leads to the equation
\[
 \mathcal J^*((A^{-1})^*)=Y+DW(Y),
\]
where $\mathcal J$ is the Jacobian on vector functions of $S$. Indeed the pairing with a vector polynomial $P(Y)$ on the left gives the trace of the Jacobian of $P$ in the $Y$ variables, by cancelling $A$ on the right of the chain rule. In the gradient case one asks for $A$ strictly positive.

Guionnet and Shlyakhtenko \cite{gs} solve this problem for a small analytic perturbation. The equation for the system reduces to a scalar equation involving the logarithm of the Jacobian. One obtains a cyclic gradient with positive Jacobian and an analytic inverse.

For convex potentials see Dabrowski, Guionnet and Shlyakhtenko \cite{dgs}, and for an infinite family see Nelson and Zeng \cite{nz}. Jekel \cite{jek} uses a heat flow which allows some of the variables to stay fixed. Jekel, Li and Shlyakhtenko \cite{jls} obtain triangular transport at the $C^*$-level.

For us the data come in the order
\[
 \text{moments}\ \to\ \text{free cumulants}\
 \to\ \text{conjugate variables}\ \to\ \text{transport}.
\]
We construct a flow, with no assertion of monotonicity of the final change of variables. To see the connection with the conjugate variables, write $I=J\sqcup L$, with $J$ the indices we want to keep. In a free product use the family
\[
 X_i(t)=
 \begin{cases}
 X_i&i\in J,\\
 tX_i+\sqrt{1-t^2}\,S_i&i\in L,
 \end{cases}
 \qquad 0\leq t\leq1 ,
\]
where $S$ is free from $X$. Assume centering and identity covariance. Write $r(w)$ for the number of letters of $w$ in $L$. By multilinearity and freeness the cumulants of length at least $3$ are
\[
 K_w(t)=t^{r(w)}K_w .
\]
We can start with this formula even in the absence of a law. More precisely, we take $K_1=0$, $K_2(i,j)=\delta_{ij}$ and prescribe the higher tensors subject to
\[
 K_{i_1\ldots i_n}=K_{i_2\ldots i_n i_1},\qquad
 \bar K_{i_1\ldots i_n}=K_{i_n\ldots i_1}.
\]
Keeping the first $2$ cumulants fixed, we want to construct for $i\in L$ the velocities
\[
 V_i(t)=\frac{X_i(t)-\xi_i(t)}t
\]
with a continuous interpretation at zero. The variables in $J$ have velocity zero.

Let $H=l^2(I)$, with its usual real basis. A word $w$ has reversal $\widehat w$ and length $|w|$. We use $\emptyset$ for the empty word. With $X_w$ the product in the indicated order, the formal functional at time $t$ is given by
\[
 \tau_t(X_w)=\sum_{\pi\in NC(|w|)}\prod_{B\in\pi}K_{w|B}(t).
\]
Here $NC(n)$ denotes the noncrossing partitions of $n$ cyclically ordered points, with the conventions of Nica and Speicher \cite{ns}. The empty moment is one. Rotation and reversal show that $\tau_t$ is tracial and respects the adjoint. For positivity we first let all the variables move, so that at zero we have the semicircular law.

In \cite{sparse} the corresponding flow was constructed using the Euclidean norms of the higher cumulants. Consider a free product of $d$ copies of the same small perturbation of a single semicircular variable. A higher cumulant tensor is supported on constant words, with the same value $c_n$ on each. Its Euclidean norm is $\sqrt d\,|c_n|$. At any proper cut the matrix takes the constant words to the corresponding constant words with coefficient $c_n$. Its norm is $|c_n|$. We want the latter estimate to work throughout the flow, also when the perturbations interact.

\section{Cuts and Appell polynomials}

We first take $I$ finite. The basic estimates concern tensors which need not themselves be invariant under rotation.

\begin{defn}
For a tensor $A$ of order $n\geq2$ write
\[
 \gamma(A)=\max_{U}\|A_{U,U^c}\|,
\]
where $U$ runs through proper nonempty cyclic intervals and the entries in $U$ index the columns of the matrix. The norm is the Hilbert space operator norm. We use the same definition in countable dimension, requiring each matrix to give a bounded operator.
\end{defn}

The ordering within each side makes no difference. Reversal, cyclic permutation and conjugation preserve $\gamma$. Acting on one leg by a contraction cannot increase $\gamma$. It is important to exclude the empty interval.

\begin{lem}\label{glue}
Contract $2$ tensors $A,B$ along equally long nonempty consecutive strings, in opposite orders, leaving at least one free leg on each. Read the remaining legs in circular order. The tensor $C$ obtained in this way satisfies
\[
 \gamma(C)\leq\gamma(A)\gamma(B)
\]
for the bilinear contraction in the standard basis.
\end{lem}
\begin{proof}
Fix an input interval of $C$ and color the remaining legs as outputs. The free legs of $A$ and $B$ form $2$ arcs. Direct the common string from one tensor to the other. We need each tensor to have at least one input and one output, consecutive in the local circular order.

Here are $2$ cases where both arcs meet the input interval. In the second picture the arc of $A$ lies entirely in that interval. One horizontal arrow denotes the whole string of contracted legs.
\[
\begin{tikzpicture}[x=1cm,y=1cm,baseline=-.6ex,>=stealth,
 tensor/.style={draw,rounded corners=2pt,minimum width=12mm,minimum height=7mm},
 every node/.style={font=\small}]
 \foreach \x in {0,6}{
  \begin{scope}[xshift=\x cm]
   \node[tensor] (a) at (0,0) {$A$};
   \node[tensor] (b) at (2.6,0) {$B$};
   \draw[->] (a.east) to node[above] {$s$} (b.west);
   \draw[->] (0,-.96) node[below] {$I_A$} to (a.south);
   \draw[->] (2.6,-.96) node[below] {$I_B$} to (b.south);
   \draw[->] (b.north) to (2.6,.96) node[above] {$O_B$};
   \ifnum\x=0
    \draw[->] (a.north) to (0,.96) node[above] {$O_A$};
   \fi
  \end{scope}
 }
\end{tikzpicture}
\]
The lower legs are inputs and the upper ones outputs. In the first picture $A$ sends $I_A$ to $(O_A,s)$ and $B$ sends $(s,I_B)$ to $O_B$. In the second, $s$ is the only output of $A$.

If both arcs contain both colors, there is one color change inside each arc and either direction works. If one arc has just one color, direct the string away from this arc for input color and towards it for output color. At the other arc the common string takes the place of the monochromatic arc, with its color. This also covers the case of $2$ monochromatic arcs. We now have a composition of $2$ matrices, tensored with identities and with permutations of tensor factors. Taking norms gives the result.
\end{proof}

We use the free Appell polynomials of Anshelevich \cite{ansh}. We omit $t$ for the moment. The indeterminates $z_i$ do not commute with one another, but commute with the coefficients. Put
\[
 \sum_w W_w z_w=\left(1-\sum_i X_i z_i+\sum_{|w|\geq1}K_w z_w\right)^{-1}.
\]
Thus $W_\emptyset=1$, $W_w^*=W_{\widehat w}$, and
\[
 W_{iu}=X_iW_u-\sum_{u=pa}K_{ip}W_a .
\]
Write $W(f)=\sum_w f_w W_w$, $m(p,q)=\tau(W_p W_q)$ and $G_{uv}=m(\widehat u,v)$. We call $G$ the Gram matrix even before proving positivity. The next $2$ identities are Lemmas 2.2 and 2.3 of \cite{sparse}. We include the arguments since the order of the pieces will matter.

\begin{lem}\label{product}
In $\tau(W_{w_1}\ldots W_{w_k})$ retain the noncrossing partitions with no block contained in one word, with the usual cumulant weights. In particular $\tau(W_w)=0$ for nonempty $w$. We have
\[
 W_u W_v=\sum_{u=ap,\ v=qc}m(p,q)W_{ac},
\]
with empty pieces allowed in all cuts.
\end{lem}
\begin{proof}
Expanding the defining inverse amounts to marking disjoint interval blocks in each word, with a minus sign per marked block. In the remaining moment insert these blocks back. For any fixed noncrossing partition the marks may be chosen among its interval blocks lying in single words. If a block lies in a single word, an innermost such block is an interval. Inclusion and exclusion give the first formula.

For the product, use induction on the first length, beginning with the empty word. Expand $X_iW_uW_v$ using the induction hypothesis. In $X_iW_{ac}$ the terms consuming $i$ and a prefix of $a$ cancel with the recursion for $W_{iu}$. The terms leaving $i$ give the desired cuts leaving it. The others have coefficients
\[
 m(p,q)K_{iar},\qquad u=ap,\qquad v=qrs,\qquad |r|\geq1,
\]
multiplying $W_s$. These sum to the coefficient consuming the whole of $iu$, by exposing the block of $i$ in the moment of $W_{iu}W_{qr}$ and summing over the cuts of the second word.
\end{proof}

There are $2$ different ways in which the middle word of a triple product can behave. In one of them the whole middle word disappears. We will cancel this part exactly.

\begin{lem}\label{triple}
For arbitrary words $u,b,v$ we have
\[
 \begin{split}
 W_u W_b W_v={}&\sum_{\substack{u=ap,\ b=rhs,\ v=qc\\|h|\geq1}}
 m(p,r)m(s,q)W_{ahc}\\
 &+\sum_{u=ap,\ v=qc}m(b,qp)W_aW_c ,
 \end{split}
\]
where the reversed order of the pieces $q,p$ in the last line uses traciality.
\end{lem}
\begin{proof}
Expand the first $2$ factors and then multiply by the third. The terms keeping a piece of $b$ give the first line. At given cuts $u=ap,v=qc$ the other terms contributing to $W_{ac}$ have total coefficient
\[
 \sum_{p=tf,\ b=rk}m(f,r)m(tk,q)=\tau(W_pW_bW_q).
\]
Expand this trace in the order $W_bW_qW_p$ by first multiplying the last $2$ factors. The result is $\sum_{q=gj,\ p=li}m(j,l)m(b,gi)$. Regrouping the cuts $l,j$ into the product $W_{al}W_{jc}$ gives the last line.
\end{proof}

Put $\gamma_n=\gamma(K_n)$. Along our path the same upper bounds apply, since the factors $t$ act by contractions on individual legs.

\begin{lem}\label{est}
Suppose $\gamma_n\leq1$ for $n\geq3$. The blocks of $G$ with lengths $a,b$ satisfy $\|G_{ab}\|\leq2^{a+b}$. For homogeneous coefficient vectors $f_j$ of degrees $n_j$ we have
\[
 |\tau(W(f_1)\ldots W(f_k))|\leq\prod_j4^{n_j}\|f_j\|_2 .
\]
In a faithful tracial realization we therefore have $\|W(f)\|\leq4^n\|f\|_2$ in degree $n$.
\end{lem}
\begin{proof}
In a moment of $2$ words every block joins the words, taking successive pieces from the middle outwards. For fixed cuts the resulting matrix is a tensor product of proper cuts of cumulants, up to permutations. The covariance has norm one. The number of choices of cuts is at most $2^{a+b}$.

For the second assertion contract one partition at a time. Order the coefficient tensors by the order of the words, inserting each cumulant immediately after the first word it meets. Direct all lines from earlier to later vertices. Each cumulant receives exactly the legs of its first word and sends out the others. Both sets are nonempty and give a cyclic cut. At a coefficient vertex any division into inputs and outputs, including an empty side, costs at most the Euclidean norm. Performing the contractions in the indicated order, carrying the unused tensor factors by identities, proves the bound for a single partition. There are at most $4^{\sum n_j}$ partitions. Finally use high moments of $W(f)^*W(f)$ and faithfulness.
\end{proof}

\section{Solving for the conjugate variables}

From now on we assume that
\[
 M=M(K)=\sum_{n\geq3}16^{n-2}\gamma(K_n)\leq\frac1{400}.
\]
For $i\in L$ and $|w|\geq2$ put
\[
 a_{iw}(t)=t^{r(w)}K_{i\widehat w},
\]
and put zero elsewhere. The tensor with the index $i$ included has cut norms bounded by $\gamma_{1+|w|}$, by reversal, cyclicity and the coordinate projections. We will solve $Gv_i=a_i$ one letter at a time, without estimating the inverse of the whole Gram matrix.

Let $e_w$ denote a word vector and $L_p e_z=e_{pz}$. Exposing the innermost block gives
\[
 G_{uv}=\sum_{\substack{u=pa,\ v=qb\\|p|,|q|\geq1}}K_{\widehat p q}(t)G_{ab}
 \qquad (|u|+|v|\geq1),
\]
with $G_{\emptyset,\emptyset}=1$. Separating the covariance, we obtain
\[
 L_jG e_z=G e_{jz}
 -\sum_{\substack{z=by,\ |p|\geq1\\ |p|+1+|b|\geq3}}
 K_{\widehat p j b}(t)L_p G e_y .
\]
The word $p$ in this sum has arbitrary positive length. The program {\tt appell.py} tests this recursion and the identities of Section 2 on random cumulants of orders $3,4,5$.

\begin{prop}\label{velocity}
There are formally self-adjoint series $V_i=\sum_z v_{iz}W_z$ with $V_i=0$ on $J$, satisfying
\[
 \tau_t(V_i W_{\widehat w})=a_{iw}(t),\qquad
 \sum_{m\geq1}12^m\gamma(v_m(t))\leq16M .
\]
Here $v_m$ includes the first index $i$ and $m$ word indices. There is no constant coefficient and the series of tensors is continuous in the indicated norm.
\end{prop}
\begin{proof}
Represent $e_w$ by $L_wG e_\emptyset$. More generally a state $(w,z)$ represents $L_wG e_z$. Start with coefficients $a_{iw}$ and empty $z$, keeping $i$ throughout. For $w=uj$ the preceding formula replaces $(uj,z)$ by
\[
 (u,jz)\qquad\text{and}\qquad
 (up,y)\ \text{ with coefficient }\ -K_{\widehat p j b}(t),\quad z=by ,
\]
using the same restrictions. When the first word is empty, put the coefficient into $v_{iz}$. Its contribution represents $G e_z$. Every terminal word $z$ is nonempty, since only the first operation can finish the procedure.

Group by the sequence of lengths and operations, summing over the letter labels. At each stage the tensor is read in the order $(i,w,z)$. The second operation replaces a consecutive string $(j,b)$ by $p$. The other tensor can be read in reverse order as $(\widehat b,j,p)$. Thus this is exactly Lemma~\ref{glue}, with the leg $i$ always left over. The first operation only moves the boundary.

Give a state of lengths $l,m$ the weight $16^l12^m$ times the cut norm of its tensor. The total starting weight is at most $16M$. At each step the sum of child weights divided by the parent weight is at most
\[
 \frac{12}{16}+
 \sum_{\substack{a\geq1,\ b\geq0\\a+b+1\geq3}}
 16^{a-1}12^{-b}\gamma_{a+b+1}
 \leq\frac34+\frac{M}{1-1/192}<\frac45 .
\]
Here $a,b$ count the new letters and the deleted letters. The child weights here include terminal children. Freeze these children, expanding only the active ones. The total weight can only decrease. Thus the sum of terminal weights is at most the initial one and the weight still active after $h$ steps is at most $(4/5)^h16M$. These majorants also give uniform convergence in $t$, by first truncating the initial lengths and then the finitely many levels of the resulting series.

To verify the equation, use on the represented vectors the norm $\sum_n4^{-n}\|f_n\|_2$. With $i$ fixed, a tensor on $(i,w,z)$ has slice of Euclidean norm at most its cut norm. On the last $m$ letters $G$ costs at most $2^{m+1}$ into this space by Lemma~\ref{est}, and prepending $l$ letters costs $4^{-l}$ with all their indices retained. Thus the remaining represented terms tend to zero. The initial sum equals $a_i$, and the terminal sum equals $Gv_i$.

Finally $\tau_t(V_i W_{\widehat w})=(Gv_i)_w$ by cyclicity. Conjugation and reversal give the same equations for the adjoint, since $\bar a_{i\widehat w}=a_{iw}$. Averaging with this solution preserves the bounds and gives the assertion.
\end{proof}

We can already verify the integration by parts formula. Its terminology as a statement about operators will be justified by the transport theorem below.

\begin{prop}\label{score}
For the moving variables $i\in L$ the elements
\[
 \xi_i(t)=X_i-t V_i(t)
\]
satisfy the conjugate variable identities against every polynomial for $\tau_t$.
\end{prop}
\begin{proof}
Differentiating the defining inverse gives $\partial_i W_w=\sum_{w=uiv}W_u\otimes W_v$. Its double trace vanishes except at $w=i$, where it is one. On the other hand $\tau_t(X_iW_w)=K_{iw}(t)$ for nonempty $w$, since every block must use $i$. For $|w|\geq2$ this is precisely $t\,a_{i\widehat w}$. The empty word gives zero by centering. The Appell polynomials span by triangularity.
\end{proof}

\section{An invertible flow}

Let $\mathcal D_t$ differentiate the coefficients and act by the product rule with $\mathcal D_tX_i=V_i$. We first do this on polynomials. Write a dot for differentiation of numerical cumulants. The marked letter formula is
\[
 \sum_{l=piq}\tau_t(V_iW_{qp})=\dot K_l(t).
\]
Indeed for $|l|\geq3$ each marked position from $L$ gives $t^{r(l)-1}K_l$, and there are $r(l)$ of them. When there are none the sum is zero. Both sides vanish also in the first $2$ degrees. The cancellation below is the one in Theorem 4.1 of \cite{sparse}. When $J=\emptyset$, the parameter in that paper is $t^2$. The marked letter formula gives the version with some variables fixed.

\begin{lem}\label{cancel}
The derivative of the moving basis is
\[
 \mathcal D_t W_w=
 \sum_{w=uiv}\sum_b v_{ib}
 \sum_{\substack{u=ap,\ b=rhs,\ v=qc\\|h|\geq1}}
 m(p,r)m(s,q)W_{ahc}.
\]
In particular $\frac{d}{dt}\tau_t(P)=\tau_t(\mathcal D_t P)$ for any polynomial with differentiable coefficients.
\end{lem}
\begin{proof}
Differentiating the defining inverse gives
\[
 \mathcal D_t W_w=\sum_{w=uiv}W_u V_i W_v
 -\sum_{w=alc,\ |l|\geq1}\dot K_l W_a W_c .
\]
The second line of Lemma~\ref{triple} cancels the last sum by the marked letter formula. This proves the identity. Its right hand side has no constant Appell coefficient. Expanding $P$ in the moving basis proves the trace assertion. All the sums for fixed input converge by Lemma~\ref{est} and Proposition~\ref{velocity}.
\end{proof}

The middle piece $h$ is nonempty. This is the reason we can use a proper cut of the velocity. Before the cancellation one would have to estimate traces of part of the input tensor, such as $f\to\sum_i f_{ii}$, of norm $\sqrt{|I|}$.

Write $B_t$ for the matrix of the displayed formula, the input indexing its columns. For $R>0$ put $\mathcal A_R=\{f:|f|_R<\infty\}$, where
\[
 |f|_R=\sum_{n\geq0}R^n\|f_n\|_2 .
\]
We only use these as spaces of coefficients. By Lemma~\ref{est} all moments of lists of Appell series extend to continuous multilinear functionals on $\mathcal A_4$.

\begin{lem}\label{scale}
For $5\leq R\leq9$ and a homogeneous input $f_n$ we have
\[
 |B_t f_n|_R\leq 11M n R^n\|f_n\|_2.
\]
For $5\leq r<R\leq9$ the map $B_t:\mathcal A_R\to\mathcal A_r$ is norm continuous in time, of norm at most $99M/(R-r)$.
\end{lem}
\begin{proof}
Fix the marked position and the lengths $P,Q,l,k,j$ of $p,q,r,h,s$ in Lemma~\ref{cancel}. Write $m=l+k+j$. Apply the moment matrices on $p,q$, leaving the other legs alone. Then apply the velocity matrix from $(s,i,r)$ to $h$, a proper cut. The norm cost is at most
\[
 2^{P+Q+l+j}\gamma(v_m),
\]
and the resulting degree is $n-1-P-Q+k$. Dividing by $R^n$, summing the $4$ geometric series in $P,Q,l,j$ and using $m\geq1$, the cost per position is at most
\[
 \frac1R(1-2/R)^{-4}\sum_{m\geq1}R^m\gamma(v_m)
 \leq\frac{16M}{12}(1-2/5)^{-4}<11M
\]
when $M>0$. The case $M=0$ is immediate. Now $n(r/R)^n\leq R/(R-r)$ and tends to zero with $n$. We can truncate input degrees and then the degrees of the velocity uniformly, proving continuity.
\end{proof}

We can now construct the change of variables. Write $P_t(f)$ for the Appell expansion at time $t$. All free products below are reduced, with respect to the given traces.

\begin{thm}\label{finite}
Let $I$ be finite. Suppose the tensors $K_n$ are cyclic and conjugated by reversal, with $K_1=0$, $K_2(i,j)=\delta_{ij}$ and $M(K)\leq1/400$. They are the free cumulants of self-adjoint generators $X_i$ of $\mathcal S_I$ with
\[
 \left\|\sum_i x_i(X_i-S_i)\right\|\leq800M(K)\|x\|_2
\]
for all $x\in\mathbb C^I$. For each $J\subset I$ we have a trace preserving isomorphism
\[
 C^*(X)\simeq C^*(X_j\mid j\in J)*\mathcal S_{I-J}
\]
fixing the first factor pointwise. It extends normally in the trace representations.
\end{thm}
\begin{proof}
Solve $f'=-B_t f$ by the ordered integral series $U(t,s)$. Its term of order $l\geq1$ is
\[
 (-1)^l\int_s^t dt_1\int_s^{t_1}dt_2\ldots
 \int_s^{t_{l-1}}dt_l\, B_{t_1}\ldots B_{t_l}.
\]
For $5\leq r<R\leq9$ put $b=R-r$ and divide this loss equally among the $l$ factors. By Lemma~\ref{scale} the bound is
\[
 \frac1{l!}\left(\frac{99Ml|t-s|}{b}\right)^l
 \leq (99eM/b)^l .
\]
This is summable for $b\geq1$. With an extra unit of radius we can differentiate either endpoint, obtaining $\partial_t U(t,s)=-B_tU(t,s)$ and $\partial_s U(t,s)=U(t,s)B_s$. Hence $U(s,t)U(t,s)=1$ from $\mathcal A_9$ into $\mathcal A_5$, by differentiating the product with the intermediate radius $7$.

Take a finite list of polynomial inputs $f^j$ and set $f^j(t)=U(t,s)f^j$. The joint formal $*$-moments of $P_t(f^j(t))$ are constant. Indeed cut off each series at degree $h$ by $Q_h$. By Lemma~\ref{cancel} the derivative of a moment replaces one factor at a time by the Appell series with coefficients
\[
 Q_h(f^j)'(t)+B_t Q_h f^j(t)
\]
or its adjoint. The rule respects adjoints by our choice of velocity. The displayed vectors tend uniformly to zero in $\mathcal A_5$, since our paths are continuous in $\mathcal A_7$, continuously differentiable in $\mathcal A_6$, and truncation is uniform on compact subsets. All other vectors stay bounded there. Lemma~\ref{est} allows integration and passage to the limit, without any positivity assumption.

First let $J=\emptyset$. At zero we have the free semicircular family $S$. At time $1$ we can therefore realize the prescribed law in $\mathcal S_I$ by
\[
 Y_i=P_0(U(0,1)e_i).
\]
Indeed the moments agree, and the $Y_i$ are self-adjoint since $\tau((Y_i-Y_i^*)^*(Y_i-Y_i^*))=0$. Applying the same argument to the list consisting of the letters and a polynomial vector $f$ gives
\[
 P_1(f)(Y)=P_0(U(0,1)f).
\]
By Lemma~\ref{est} and truncation this holds for $f\in\mathcal A_7$. Taking $f=U(1,0)e_i$ recovers $S_i$. Thus the $Y_i$ generate $\mathcal S_I$. Using the whole decrease of radius from $9$ to $5$ in the ordered series gives
\[
 \left\|\sum_i x_i(Y_i-S_i)\right\|\leq 9\sum_{l\geq1}\left(\frac{99eM}{4}\right)^l\|x\|_2
 \leq 800M\|x\|_2.
\]
We can take $X_i=Y_i$ in the statement.

Now take arbitrary $J$. Both endpoint laws are realized, the one at zero by a reduced free product. All joint moments are preserved, so on polynomials the assignment $P_s(f)\to P_t(U(t,s)f)$ respects products, adjoints and relations by faithfulness. It preserves norms by taking high moments of $P^*P$. The opposite evolution gives the inverse by the same truncation argument. The constant letter vectors belonging to $J$ are stationary. The unitary on the tracial GNS spaces gives the normal extension.
\end{proof}

The conjugate variables in Proposition~\ref{score} belong to the generated $C^*$-algebra by Lemma~\ref{est}. Taking $J=\emptyset$ at $t=1$ gives finite free Fisher information. By Mai, Speicher and Weber \cite{msw} every nonzero noncommutative polynomial in these self-adjoint variables has trivial kernel. The same holds in any larger finite algebra with the same faithful trace, since the kernel projection belongs to the algebra generated by the variables. In particular the polynomial algebra generated by the $X_i$ has no zero divisors.

There is a version for matrices. Call a square matrix $P$ of noncommutative polynomials full when it has no factorization through a rectangular matrix with fewer columns. Finite free Fisher information gives maximal free entropy dimension \cite{voi}. By Mai, Speicher and Yin \cite{msy} the operator $P(X)$ then has trivial kernel for every full $P$. We will use this in Sections 8, 11 to find the limits of the present generators.

Here is a numerical example with $3$ variables. We take complex cyclic tensors $K_3,K_4$ conjugated by reversal, with $K_n=0$ for $n\geq5$. We truncate the Gram system and the flow at degree $4$ or $5$. The table gives the largest error in the moments of order $6$, over all $729$ words, for the same tensors at $3$ different scales.

\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{|c|c|c|c|}
\hline
$M(K)$ & $10.77$ & $21.54$ & $43.08$\\
\hline
Degree $4$ & $2.90\cdot10^{-4}$ & $1.13\cdot10^{-3}$ & $4.36\cdot10^{-3}$\\
\hline
Degree $5$ & $6.54\cdot10^{-7}$ & $6.92\cdot10^{-6}$ & $6.05\cdot10^{-4}$\\
\hline
\end{tabular}
\end{center}

The values are rounded. The program {\tt flow.py} integrates from $1$ to $0$ and computes the resulting moments in the semicircular algebra. All $3$ examples are outside the range of the theorem and give no estimate for the infinite series.

\section{Symmetries and infinite families}

The changes of generators can preserve symmetries. For an orthogonal matrix $v$ representing a compact quantum group use the right action
\[
 X_i\to\sum_j X_j\otimes v_{ji}.
\]
Invariance of the law means that each moment form is an intertwiner to the trivial representation. A noncrossing partition can be evaluated by successively removing interval blocks. Induction therefore gives the same characterization in terms of cumulant forms. We use the tensor category conventions of Woronowicz \cite{tk}.

\begin{prop}\label{sym}
In finite dimension the isomorphism of Theorem~\ref{finite} intertwines every orthogonal quantum symmetry of the law preserving the subspaces spanned by the $2$ sets of basis vectors indexed by $J,L$.
\end{prop}
\begin{proof}
We use the argument of Lemma 8.1 of \cite{aspects}. The diagonal operators with entries $1,t$ on the $2$ subspaces are intertwiners. Thus the time dependent cumulant forms are invariant. The Appell recursion is equivariant, as are the forms $m$ on successive words.

The initial coefficient map from $i$ to $w$ in Proposition~\ref{velocity} is obtained by bending the legs of $K_{\widehat w i}$ with nested cups and applying the diagonal operators and projections. The replacement of $(j,b)$ by $p$ has coefficients $K_{\widehat p j b}(t)$, again obtained by bending the first legs with the standard cups. These operations are intertwiners. The argument uses the order of the words, with no interchange of tensor factors. Taking the adjoint of the series preserves covariance since the entries of $v$ are self-adjoint.

The $2$ contractions in Lemma~\ref{cancel} are on adjacent strings after insertion of the velocity. Hence $B_t$ and the iterated integrals intertwine on each pair of degrees, by truncation and passage to the limit. The actions extend to the reduced models, since invariance gives equality of the traces of all powers of $P^*P$ before and after the action, with the faithful reduced Haar trace on the second leg. Passing to the norm limits of the series gives the assertion.
\end{proof}

With infinitely many coordinates there is a small point about consistency. Isomorphisms produced for different finite subsets need not restrict to one another. We therefore pass to the limit in the coefficient operations of the previous sections, which are canonical, and not in the isomorphisms themselves.

\begin{thm}\label{countable}
For a countable set $I$ and cyclic tensors $K_n$ conjugated by reversal, with $K_1=0$, $K_2(i,j)=\delta_{ij}$ and $M(K)\leq1/400$, the conclusions of Theorem~\ref{finite} hold, with $x$ finitely supported in the norm estimate. The construction commutes with every permutation preserving the tensors and the decomposition $I=J\sqcup L$.
\end{thm}
\begin{proof}
Exhaust $I$ by finite sets and compress on all legs. The cut norms do not increase. By Theorem~\ref{finite} the finite laws are positive and by the moment formula they agree on common polynomials. Since $\|X_iP\|_2\leq4\|P\|_2$ in each finite corner by Lemma~\ref{est}, the tracial GNS construction gives bounded generators. The same applies at time zero.

At each proper cut the coordinate compressions extended by zero converge strongly together with their adjoints. The same holds after any fixed sequence of operations in Proposition~\ref{velocity}. Indeed the composition in Lemma~\ref{glue} uses only tensor products and compositions of uniformly bounded strongly converging operators. The geometric bounds in the proposition are uniform in the compression and the lengths have a common summable majorant. Thus the velocity matrices converge strongly at every cut.

The moment matrices between $2$ words are finite sums of tensor products at fixed degrees. The formula of Lemma~\ref{scale} gives strong convergence of $B_t$ from $\mathcal A_R$ to $\mathcal A_r$ for $5\leq r<R\leq9$. Indeed we first use finite degree inputs and truncate the velocity, and then use the uniform bounds for both tails. In the ordered integrals split the radii as before. Dominated convergence for each term and the uniform geometric bound give strong convergence of the evolution for losses at least one, in either direction. The identity term can be extended by the identity on the whole space.

For a fixed finite word the Appell polynomial at either endpoint is unchanged once its letters are present. Evaluation of the transported vectors thus converges in operator norm by Lemma~\ref{est}, first on finite coefficient vectors and then by density. The finite moment identities and inverse evolutions pass to the limit. This proves the theorem, since the coefficient operations themselves are independent of the exhaustion and commute with relabelling.
\end{proof}

As an application take freely independent copies $Z^{(j)}$ of a centered tracial family with identity covariance and put
\[
 X^{(p)}=\frac{Z^{(1)}+\ldots+Z^{(p)}}{\sqrt p}.
\]
The higher cuts scale by $p^{1-n/2}$. If $\gamma(K_n(Z))\leq C^n$ for $n\geq3$, then $M(K(X^{(p)}))=O(p^{-1/2})$, giving relative transport for all large $p$. In finite dimension the exponential bound follows for bounded variables by noncrossing inversion. In countable dimension it is a uniform assumption.

\section{Mixed Gaussian systems}

Let $Q=(q_{ij})$ be real symmetric on a finite or countable set $I$, with $\sup|q_{ij}|<1$. Consider the mixed $q$-Gaussians $X_i^Q$ of Bozejko and Speicher \cite{bs} and Speicher \cite{spe}. For the operator algebras and transport see Junge and Zeng \cite{jz} and Nelson and Zeng \cite{nzf,nz}. The odd moments vanish. In an even moment we sum over all pairings $\pi$, requiring the labels at the ends of each string to agree, and using the weight
\[
 \prod_{\{e,f\}\text{ crossing in }\pi}q_{i_e i_f}.
\]
At $Q=0$ only the noncrossing pairings survive, giving a free semicircular family.

\begin{lem}\label{qbound}
Put $\eta=\sup_i(\sum_j |q_{ij}|^2)^{1/2}$. If $\eta\leq1/2$, we have
\[
 \gamma(K_4)=\eta,\qquad
 \gamma(K_{2m})\leq 8^m(2\eta)^{m-1}\qquad(m\geq2).
\]
The estimates hold also for a countably infinite matrix.
\end{lem}
\begin{proof}
We can work in a finite corner. Join strings which cross. The endpoints of the connected components give a noncrossing partition. Indeed the unions of the chords of $2$ distinct components are disjoint connected sets in the disc, so their boundary points cannot alternate. Conversely crossing-connected pairings on the blocks of a noncrossing partition have no crossings between blocks. By multiplication of weights and the moment-cumulant formula, only connected pairings contribute to the cumulant.

At order $4$ the tensor is $\delta_{ik}\delta_{jl}q_{ij}$ on $i,j,k,l$. The one-letter cut has orthogonal columns of norms given by the row norms of $Q$. The middle cut is a weighted permutation. This gives the equality.

Fix a proper cyclic cut and a connected pairing. At least one string must join the $2$ sides, since strings confined to different intervals cannot cross. The matrix splits into disjoint rectangular blocks according to the labels on the joining strings, which occur on both sides. Fix these labels and use the Hilbert-Schmidt norm in the block. The squared norm is a sum of squared weights over the labels of the remaining strings.

Root a spanning tree of the crossing graph at a joining string. For each unfixed label retain its edge to its parent. Bound every other squared factor by $\eta^2$. Sum the unfixed labels from the leaves upwards, at cost at most $\eta^2$ per edge retained. This bounds the operator norm of the term by $\eta^{cr(\pi)}$, where $cr$ counts crossings.

There are at least $m-1$ crossings. For each of the at most $4^m$ opening and closing patterns, closing a string with $j$ newer strings still open accounts for $j$ crossings. At weight $1/2$ each closing thus costs at most $\sum_{j\geq0}2^{-j}=2$. Summing gives
\[
 \sum_{\pi\text{ connected}}\eta^{cr(\pi)}
 \leq (2\eta)^{m-1}\sum_\pi 2^{-cr(\pi)}
 \leq (2\eta)^{m-1}8^m ,
\]
as claimed.
\end{proof}

The program {\tt mixed.py} compares the moments with the expansion over connected pairings and checks the estimates at orders $4,6$. For infinitely many variables Nelson and Zeng \cite{nz} use a sum over all rows involving $\sum_j|q_{ij}|^{1/2}$. Here all rows can be translates of the same nonzero row. We write $F_d$ for the free group on $d$ generators. We keep the ranks to record the generators and inclusions, independently of the isomorphism results of OpenAI \cite{openai} and Shlyakhtenko \cite{shl}.

\begin{thm}
Let $Q$ be real symmetric on a finite or countable set $I$ with $\sup_i(\sum_j |q_{ij}|^2)^{1/2}\leq10^{-6}$. For the mixed $q$-Gaussians we have
\[
 C^*(X_i^Q\mid i\in I)\simeq\mathcal S_I,\qquad
 W^*(X_i^Q\mid i\in I)\simeq L(F_{|I|})
\]
by trace preserving isomorphisms intertwining the permutations preserving $Q$. For any $J\subset I$ we can keep the variables indexed by $J$ and replace the others by a free semicircular family free from them.
\end{thm}
\begin{proof}
The term of degree $4$ in $M$ is at most $256\cdot10^{-6}$. Starting at degree $6$ the bound of Lemma~\ref{qbound} gives a geometric majorant with first term $16^4\cdot8^3(2\cdot10^{-6})^2$ and ratio $4096\cdot10^{-6}$. Their sum with the fourth order contribution is less than $1/400$. Apply Theorems~\ref{finite} and~\ref{countable}, with Proposition~\ref{sym} in finite dimension. The von Neumann algebra of a free semicircular family is the free product of $|I|$ copies of $L(\mathbb Z)$.
\end{proof}

For instance let $\Gamma$ be a countable group and take $q_{gh}=a(g^{-1}h)$ for a real function with $a(g)=a(g^{-1})$ and $\|a\|_2\leq10^{-6}$. The left shift on the mixed system is conjugate to the free semicircular shift. In particular
\[
 W^*(X_g^Q\mid g\in\Gamma)\rtimes\Gamma\simeq L(\Gamma*\mathbb Z).
\]
Indeed replace each semicircular variable by the same measurable invertible change to a Haar unitary. The free group on these unitaries, acted upon by translation, gives the semidirect product with generators $g\in\Gamma$ and $z_h$, subject to $gz_hg^{-1}=z_{gh}$. Eliminating the $z_h$ except at the identity gives the indicated free product. On $\mathbb Z$ we may take $a(j)=\varepsilon/(1+|j|)$ for small $\varepsilon>0$.

For constant $q\ne0$ and infinitely many variables the row condition fails. There are nonisomorphism results at both levels, by Borst, Caspers, Klisse and Wasilewski \cite{bckw} for $C^*$-algebras and by Caspers \cite{cas} for von Neumann algebras.

For $d$ variables Corollary 4.5 of Guionnet and Shlyakhtenko \cite{gs} gives a radius $q_0(d)>0$ for isomorphism. Here we can use $10^{-6}/\sqrt d$. The parameter $|q|\sqrt d$ occurs already in Corollary 29 of Dabrowski \cite{dab}, whose Theorem 34 also assumes $|q|d<1$ for finite free Fisher information. Miyagawa and Speicher \cite{miy} have since obtained Lipschitz conjugate variables for all $|q|<1$ in finite dimension. This leaves the following transport question.

\begin{question}
For the constant matrix on $d$ letters, how far beyond the range $|q|\sqrt d\leq10^{-6}$ can one obtain transport with uniform control on all normalized linear combinations?
\end{question}

\section{Linear functions on a quantum matrix}

Let $u$ be the fundamental matrix of $O_N^+$, so that its entries are self-adjoint and $u^tu=uu^t=1$. Write $Z_{ij}=\sqrt N\,u_{ij}$. We recall precisely the integration estimate needed from \cite{sparse}. For $p,q\in NC_2(2m)$ let $l(p,q)$ count the alternating cycles in their superposition. A common pair counts as one cycle. Write $\delta_p(i)$ for the condition that the indices $i$ agree on each pair of $p$, viewed as a zero-one function.

\begin{prop}\label{old}
For $N\geq4$ the odd cumulants of $Z$ vanish, and
\[
 K_{2m}(Z)_{(i_1j_1)\ldots(i_{2m}j_{2m})}
 =\sum_{p,q\in NC_2(2m)} C_m(1/N)_{pq}\delta_p(i)\delta_q(j).
\]
With $e(p,q)=m-2+l(p,q)$ we have
$\sum_{pq}(N/4)^{e(p,q)}|C_m(1/N)_{pq}|\leq12^m$.
\end{prop}
\begin{proof}
The normalized pairing Gram matrix has entries $z^{m-l(p,q)}$ with $z=1/N$ by \cite{int}. For $\pi\in NC(2m)$ restrict this matrix to the pairings refining $\pi$, invert and extend by zero. Denoting the resulting matrix by $B_\pi(z)$, we have by Proposition 7.2 of \cite{sparse}
\[
 C_m(z)=\sum_{\pi\in NC(2m)}\mu(\pi,1_{2m})B_\pi(z).
\]
By Theorems 8.2 and 8.4 of \cite{sparse} this matrix is analytic on a neighborhood of $|z|\leq1/4$. Its entries vanish to orders at least $e(p,q)$ and the sum of their absolute values on the circle is at most $12^m$.

As in the proof of Theorem 9.3 of \cite{sparse}, apply the maximum principle to linear combinations of $(4z)^{-e(p,q)}C_m(z)_{pq}$ with coefficients of modulus one. Choosing these coefficients to cancel the phases at $z=1/N$ gives the estimate. The sign change gives the odd assertion.
\end{proof}

We pass to a real subspace of the coefficient space $M_N(\mathbb R)$ with Hilbert-Schmidt orthonormal basis $A_1,\ldots,A_d$. Use the ordinary trace throughout. Put
\[
 X_i=\sum_{ab} A_i(a,b)Z_{ab},\qquad
 D=\max\left(\left\|\sum_i A_i A_i^t\right\|,
              \left\|\sum_i A_i^t A_i\right\|\right),\qquad \delta=D/N.
\]
Both matrices in $D$ are independent of the orthonormal basis. We have $ND\geq d$ by the trace. For matrix units $D$ is the largest degree on either side of the bipartite graph of the selected positions.

\begin{lem}\label{cycle}
Consider a cyclic trace of $s$ matrices with independent labels from an orthonormal list, allowing transposes at any positions. If all its labels are on one side of a cut, its Euclidean norm is at most
\[
 \sqrt N\,D^{(s-1)/2}.
\]
With $2h>0$ changes of side around the cycle the cut costs at most $D^{(s-2h)/2}$. Thus $D^{(s-2)/2}$ works for one run per side, and for all $h\geq1$ when $D\geq1$. The same holds for complex matrices with adjoints in the definition of $D$.
\end{lem}
\begin{proof}
The map sending a string of $k$ indices to the product of the corresponding matrices, with values in Hilbert-Schmidt space, has norm at most $D^{(k-1)/2}$. For $k=1$ it is an isometry. Adjoining one matrix uses the map $(B_i)\to\sum_i B_iA_i$, of norm at most $\sqrt D$ by applying its adjoint. The same holds for transposed lists. Closing the product by the trace costs $\sqrt N$.

In the mixed case take the products along the $2h$ runs of constant side. Each matrix index at a junction is shared by an input run and an output run. Thus after taking the products the remaining contraction is a permutation between the Hilbert-Schmidt tensor powers, in the matrix unit bases. The product of the bounds gives the assertion.
\end{proof}

The program {\tt cycles.py} tests these bounds on random families, at all divisions of the labels. Here is how we use them. A cycle of $p,q$ can visit the input interval several times. Accordingly put $D_0=\max(1,D)$ and $\delta_0=D_0/N$. For matrix units this changes nothing.

\begin{thm}\label{linearbound}
For the family $X$ of linear functions and $N\geq4$ we have
\[
 \gamma(K_{2m}(X))\leq12^m(16\delta_0)^{m-1},\qquad m\geq2.
\]
The same bound works at arbitrary nonempty proper cuts.
\end{thm}
\begin{proof}
After summing the row and column indices for $p,q$ the indicator tensor of Proposition~\ref{old} becomes a product of traces, one for each alternating cycle. Indeed each position contributes an edge carrying the entries of $A_i$, with the row and column labels identified at alternating junctions. Reading around the cycle gives a trace of alternating matrices and transposes.

Suppose there are $l$ cycles of which $t$ meet both sides of the cut. For a cycle on $2r$ positions Lemma~\ref{cycle} gives $\sqrt N D_0^{r-1/2}$ on one side and $D_0^{r-1}$ in the mixed case. Different cycles use different tensor legs. Multiplying and restoring the power of $N$ in Proposition~\ref{old} gives
\[
 N^{-(m-2+l)}N^{(l-t)/2}D_0^{m-(l+t)/2}
 =\delta_0^{m-1}(ND_0)^{1-(l+t)/2}\leq\delta_0^{m-1}.
\]
Indeed a single cycle meets both sides, so $l+t\geq2$. The remaining power $4^{m-2+l}$ is at most $16^{m-1}$. Summing gives the result.
\end{proof}

We give a converse at order $4$. This concerns the smallness of the cumulants, a stronger requirement than an abstract isomorphism of algebras.

\begin{prop}\label{four}
For every real coefficient space and $N\geq2$ we have
\[
 \frac{D^2-1}{N^2-1}\leq\gamma(K_4(X))\leq\frac{2ND-1}{N^2-1}.
\]
For matrix units the lower bound improves to $(D+1)/(N+1)$, attained by $D$ positions in one row. The upper bound is attained by $2$ square blocks of side $D$ on disjoint rows and columns when $2D\leq N$.
\end{prop}
\begin{proof}
Write $\alpha=(12)(34)$ and $\beta=(14)(23)$. Direct inversion of the Gram matrix of size $2$ and subtraction of the covariance terms give coefficients $1,-N$ on and off the diagonal respectively for $T=(N^2-1)K_4$. For a real matrix $F$ of size $d$ put
\[
 B(F)=\sum_{ij}F_{ij}A_i A_j^t,\qquad
 C(F)=\sum_{ij}F_{ij}A_i^t A_j .
\]
In the middle cut, reversing the output order, the $4$ terms give
\[
 T(F)=F+(Tr F)I_d-N(B^*B+C^*C)F .
\]
Both product maps have norm at most $\sqrt D$ by the proof of Lemma~\ref{cycle}. Since $Tr B(F)=Tr C(F)=Tr F$, either squared norm multiplied by $N$ absorbs $(Tr F)^2$. Thus the spectrum of this cut lies in $[1-2ND,1]$.

After transposing the list if necessary choose a real unit eigenvector $x$ of $\sum_i A_i A_i^t$ for $D$. With $F_{ij}=\langle A_i^tx,A_j^t x\rangle$ we have
\[
 Tr F=D,\qquad rank(F)\leq N,\qquad x^t B(F)x=\|F\|_2^2 .
\]
Testing the middle cut on $F$ gives the lower bound $N\|F\|_2^2-1\geq D^2-1$ for $\gamma(T)$. For $2$ blocks on disjoint rows and columns take instead the diagonal $F$ taking values $1,-1$ on the respective blocks. Its trace is zero and $\|B(F)\|_2^2=\|C(F)\|_2^2=D\|F\|_2^2$. This gives the upper extremum.

It remains to bound the one-letter cut. We can assume $ND\geq2$, since otherwise $d=1$ and the cuts have the same norm. Given a real unit vector $x$ put $A=\sum_i x_i A_i$ and
\[
 U_{ijk}=x_i\delta_{jk},\qquad V_{ijk}=Tr(A A_i^t A_j A_k^t).
\]
With a hat denoting reversal, the image of $x$ is $U+\widehat U-N(V+\widehat V)$. Put $a=\sum_i\|A^t A_i\|_2^2$ and $b=\sum_i\|A A_i^t\|_2^2$, both at most $D$. Direct contraction gives
\[
 \|U+\widehat U\|_2^2=2d+2,\qquad
 \langle U+\widehat U,V+\widehat V\rangle=2(a+b).
\]
Fixing $i$ and applying the adjoint of the product map on $j,k$ gives $\|V\|_2^2\leq Db$. Fixing $k$ instead gives $Da$. Hence
\[
 \|T x\|_2^2\leq 2d+2+(2N^2D-4N)(a+b)
 \leq 2ND+2+4N^2D^2-8ND\leq(2ND-1)^2 .
\]
This covers all cuts by cyclicity and transposition.

Finally restrict to $D$ entries on a row or column of maximal degree. There
\[
 (K_4)_{ijkl}=-\frac{\delta_{ij}\delta_{kl}+\delta_{il}\delta_{jk}}{N+1}.
\]
The numerator has middle cut norm $D+1$, by testing on the identity matrix and using the triangle inequality. The one-letter cut has orthogonal columns of norm $\sqrt{2D+2}\leq D+1$. Restriction compresses every cut, proving the remaining assertions.
\end{proof}

The programs {\tt fourth.py} and {\tt linear\_checks.py} test these bounds and the identities of the proof on random orthonormal families, and {\tt matrix\_checks.py} on all sets of positions for $N=2,3$, with the $2$ equality cases for $N\leq10$. Consequently, as $N\to\infty$ with arbitrary nonzero subspaces, we have
\[
 D/N\to0\quad\Longleftrightarrow\quad\gamma(K_4)\to0
 \quad\Longleftrightarrow\quad M(K)\to0.
\]
The implication from the degree bound to the whole series follows by summing a geometric series in Theorem~\ref{linearbound}.

\section{Positive density and nested algebras}

We first give the identification inside the real model. In particular we can adjoin entries to an already specified algebra.

\begin{thm}\label{real}
Let $u$ be fundamental for $O_N^+$ and let $A_1,\ldots,A_d\in M_N(\mathbb R)$ be Hilbert-Schmidt orthonormal. If $\max(1,D)\leq10^{-7}N$ we have
\[
 C^*(X_1,\ldots,X_d)\simeq\mathcal S_d,\qquad
 X_i=\sqrt N\sum_{ab} A_i(a,b)u_{ab}.
\]
For any finite increasing chain of real subspaces of the selected coefficient space we can choose a single isomorphism carrying the corresponding algebras onto the semicircular algebras of the same chain. We can also require the isomorphism to commute with the change of sign.
\end{thm}
\begin{proof}
The covariance is the identity by orthonormality. Proposition~\ref{four} bounds the contribution to $M$ in degree $4$ by $3\cdot16^2\delta_0$. The rest is at most
\[
 \frac{16^4\,12^3(16\delta_0)^2}{1-16^2\cdot12\cdot16\delta_0}.
\]
At $\delta_0=10^{-7}$ the sum is less than $0.00038$. Thus Theorem~\ref{finite} applies.

Choose an orthonormal basis adapted to the chain. Start with the largest space, keeping the preceding one fixed. Repeat inside that space, extending the resulting isomorphism by the identity on the free complement. Each restricted cumulant satisfies the same estimate, by compression. The sign preserves all the subspaces, so Proposition~\ref{sym} applies at each step.
\end{proof}

Let us pass to the fundamental matrix $v$ of $U_N^+$. Put
\[
 X'_i=\sqrt N\sum_{ab} A_i(a,b)v_{ab}.
\]
By free complexification \cite{u} we can take $X'_i=zX_i$ for a common Haar unitary $z$ free from the real algebra.

\begin{thm}\label{complex}
For Hilbert-Schmidt orthonormal $A_1,\ldots,A_d\in M_N(\mathbb R)$ with $\max(1,D)\leq10^{-7}N$ we have
\[
 \begin{split}
 C^*(X')&\simeq\mathcal S_{2d},\qquad W^*(X')\simeq L(F_{2d}),\\
 W^*(X_iX_j\mid i,j)&\simeq W^*((X'_i)^*X'_j\mid i,j)\simeq L(F_{2d-1}).
 \end{split}
\]
The circular identification respects a prescribed chain as in Theorem~\ref{real}.
\end{thm}
\begin{proof}
We first check the cumulants of $X'_i$ and $(X'_i)^*$. They vanish except in even degree with alternating adjoints, where they equal the corresponding cumulants of $X$.

Indeed read the word as a walk starting at zero, with steps $+1,-1$ for $zX_i,X_i z^*$. An unbalanced word has zero trace by rotation of $z$. For a balanced word the product equals the product of $z^h X_i z^{-h}$, with $h$ the upper endpoint of each step. The algebras at distinct heights are free by the reduced word rule. Thus in the moment formula only even blocks at constant upper height contribute, by sign symmetry.

These are precisely the partitions with alternating signs in every even block and no odd blocks. To see this, work from the inside out. Between successive legs of a block the intervening blocks are balanced, so the walk returns to its height and the next step must reverse the preceding one for the upper endpoints to agree. Noncrossing inversion proves the claim.

At any proper cut the $2$ alternating patterns occupy disjoint row and column sets. Thus the cut norm is unchanged. Passing to $\sqrt2 Re\,X'_i,\sqrt2 Im\,X'_i$ is unitary on the doubled list and gives identity covariance. Theorem~\ref{finite} applies with the same bound, also along the chain by the preceding argument. This gives the circular identification.

The products $(zX_i)^*zX_j=X_i X_j$ generate the fixed algebra of the sign, by averaging polynomials. Use the odd generators $s_i$ from Theorem~\ref{real}. With $H$ the distribution function of $|s_i|$ consider the Haar unitaries
\[
 z_i=sgn(s_i)\exp(\pi i H(|s_i|)).
\]
The change is invertible almost everywhere by symmetry and continuity of the law. Each generator goes to its negative under the sign. Thus the fixed algebra is the group algebra of the kernel of $F_d\to\mathbb Z_2$ sending every generator to the nontrivial element. This subgroup has rank $2d-1$.
\end{proof}

For a set $E$ of positions let $u_E=(u_e)_{e\in E}$ and use the same notation for $v$. The following answers the positive density question in \cite{sparse}.

\begin{thm}\label{marked}
Let $E\subset\{1,\ldots,N\}^2$ be nonempty with at most $10^{-7}N$ marks on each row and column. For $d=|E|$ we have
\[
 \begin{split}
 C^*(u_E)&\simeq\mathcal S_d,\qquad C^*(v_E)\simeq\mathcal S_{2d},\\
 W^*(u_E)&\simeq L(F_d),\qquad W^*(v_E)\simeq L(F_{2d}),\\
 W^*(u_eu_f\mid e,f\in E)&\simeq W^*(v_e^*v_f\mid e,f\in E)\simeq L(F_{2d-1}).
 \end{split}
\]
For each ordering the first $2$ identifications can respect all initial segments simultaneously, using semicircular and circular generators respectively. We can take $d=N[10^{-7}N]$ for $N\geq10^7$.
\end{thm}
\begin{proof}
Take the matrix units at the marked positions. The matrices $\sum_i A_i A_i^t$ and $\sum_i A_i^t A_i$ are diagonal, with entries the numbers of marks on the rows and columns respectively. Thus $D$ is the largest of these numbers. Apply Theorems~\ref{real} and~\ref{complex} to the chain obtained by adjoining one matrix unit at a time. In the complex case a circular generator uses $2$ free standard semicirculars.

For the last assertion work modulo $N$. With $k=[10^{-7}N]$ take
\[
 E=\{(i,i+j)\mid i\in\mathbb Z_N,\ 0\leq j<k\}.
\]
Each row and column has exactly $k$ marks.
\end{proof}

By the free Fisher information argument following Theorem~\ref{finite}, every nonzero polynomial in the selected $u_{ij}$, or in the selected $v_{ij}$ and their adjoints as separate letters, has trivial kernel. For the latter assertion the passage to real and imaginary parts is an invertible linear change of letters.

For an $a\times b$ rectangle with $\max(a,b)\leq10^{-7}N$ the rotations by $O_a^+\times O_b^+$, with opposite coproduct on the left, preserve the law by translation. Proposition~\ref{sym} identifies this action with the semicircular action. For $ab\geq2$ its image contains the sign and is infinite, since either side can act alone. Thus the fixed factor is an irreducible copy of $L(F_\infty)$ by Theorem 8.3 of \cite{aspects}. The previous rectangle bound was $ab\leq10^{-9}N$. On one row the radial correction of \cite{sparse} goes much further at the von Neumann level.

We can also mix the coefficients arbitrarily inside a band of $r$ cyclic diagonals. Indeed the $2$ partial sums of squares in $D$ decrease on passing to a subspace, by extending an orthonormal basis.

How far can the linear range go? The orthogonality relations give an obstruction as soon as the marks contain a large rectangle.

\begin{prop}\label{rank}
Suppose that $E$ contains all the positions of an $a\times b$ rectangle with $a+b>N$. Then the entries $u_e$ with $e\in E$ do not have maximal free entropy dimension, and in particular their free Fisher information is infinite. The same holds for the real and imaginary parts of the entries $v_e$.
\end{prop}
\begin{proof}
Permuting rows and columns, we can take the first $a$ rows and the first $b$ columns. Let $x=(x_{ij})$ be the $a\times b$ matrix of the corresponding letters and put $P=1_a-xx^t$. A factorization of $P$ through $r<a$ columns would give a matrix of rank at most $r$ at the point $x=0$, where $P$ is the identity. Thus $P$ is full, also in the presence of further letters.

Let $A$ be the block of $u$ on the rectangle and $B$ the block on the same rows and the remaining $N-b$ columns. Orthogonality of the rows gives
\[
 P(u)=1_a-AA^t=BB^t .
\]
With $M=L^\infty(O_N^+)$ the matrix $B^t$ acts from $L^2(M)^a$ to $L^2(M)^{N-b}$ and commutes with the right action of $M$. Its kernel therefore has von Neumann dimension at least $a+b-N>0$, and $P(u)$ has a kernel. We conclude by the result of \cite{msy} recalled in Section 4. In the unitary case use $1_a-AA^*=BB^*$, with the entries of $A^*$ as polynomials of degree one in the real and imaginary parts.
\end{proof}

For a square block the entries can therefore have finite free Fisher information only when $k\leq N/2$. This is also the range where a block of a classical Haar orthogonal matrix has a density. For rectangles the linear dependence on $N$ in Theorem~\ref{marked} is thus optimal up to the constant, as long as the entries themselves are to have finite free Fisher information. The proposition says nothing about other generators of the same algebra.

\begin{question}
For which fixed $\alpha\in(0,1)$ does the square block of side $[\alpha N]$ generate a free group factor for all sufficiently large $N$? Do its entries have finite free Fisher information for every $\alpha<1/2$? What is the supremum of possible limiting densities for arbitrary sets of positions?
\end{question}

\section{Polynomial approximation}

Let $E$ be a nonempty set of positions of $O_N^+$ and put $X_e=\sqrt N\,u_e$ for $e\in E$. With $S$ running through the free standard semicircular families generating $C^*(X)$ in the given trace, consider the quantities
\[
 \varepsilon_r(E)=\inf_S\ \sup_{\deg P\leq r,\ \|P(S)\|_2\leq1}
                  \|P(X)-P(S)\|.
\]
We take complex polynomials in the self-adjoint letters, with no bound on the number of monomials. The condition on $P$ is independent of the choice of $S$. We take the infimum of the empty set to be $+\infty$.

For a single generator one might simply compare spectra. For many generators we can test uniformly over all linear combinations, then over all quadratic polynomials, and so on. The question is how the answer depends on the positions.

Let $d=|E|$ and let $A$ be the incidence matrix. Write $r_i,c_j$ for its row and column sums and put
\[
 D=\max(\max_i r_i,\max_j c_j),\qquad \delta=D/N,\qquad
 R=Tr((AA^t)^2)=\sum_{ij}\left(\sum_l A_{il}A_{jl}\right)^2.
\]
We count rectangles with repetitions. In particular $R\geq D^2$ by taking both rows or both columns equal. Here are $3$ choices of positions, with $k$ denoting the side of a square.
\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{|c|c|c|c|}
\hline
Positions & Number & $D$ & $R$\\
\hline
Diagonal & $d$ & $1$ & $d$\\
One row & $d$ & $d$ & $d^2$\\
Square & $k^2$ & $k$ & $k^4$\\
\hline
\end{tabular}
\end{center}
Write $\kappa=\|K_4(X)\|_2$ for the Euclidean norm of the whole fourth cumulant tensor. We first compute this norm in terms of the marks.

\begin{lem}\label{rect}
For $N\geq2$ we have
\[
 (N^2-1)^2\kappa^2=2\left[d^2+d+N^2(R+d)
 -2N\left(\sum_i r_i^2+\sum_j c_j^2\right)\right].
\]
In particular $\kappa\asymp\sqrt R/N$ for $N\geq8$, with absolute constants.
\end{lem}
\begin{proof}
Use the $4$ indicators in the proof of Proposition~\ref{four}, with the $2$ pairings $\alpha=(12)(34)$ and $\beta=(14)(23)$. Write $I_{pq}$ for the condition that rows agree on $p$ and columns agree on $q$. Thus
\[
 (N^2-1)K_4=I_{\alpha\alpha}+I_{\beta\beta}
               -N(I_{\alpha\beta}+I_{\beta\alpha}).
\]
Each of the first $2$ indicators has squared norm $d^2$. For the last $2$ the squared norm is $R$. In either sum the overlap consists of the $d$ constant words. In a cross term either all rows agree or all columns agree, leaving $2$ freely chosen marks on that row or column. Taking the square gives the formula.

By the triangle inequality we also have
\[
 \left|(N^2-1)\kappa-N\sqrt{2R+2d}\right|\leq\sqrt{2d^2+2d}.
\]
Now $d\leq R$ and $d^2\leq NR$ by Cauchy-Schwarz on the eigenvalues of $AA^t$. This gives the comparison, as in \cite{sparse}.
\end{proof}

The program {\tt quantitative.py} checks the identity for all choices of marks at $N=2,3$. To use it for the transport problem we must distinguish $2$ polynomial bases. Let $W^X_w$ denote the Appell polynomial for the law of $X$, and $W^0_w$ the corresponding polynomial for the semicircular law, also called a Wick polynomial. We use $W^0_w(X)$ for the latter polynomial evaluated at $X$.

\begin{lem}\label{compare}
For $\delta\leq10^{-7}$ there is a free standard semicircular family $S$ generating $C^*(X)$ such that
\[
 \left\|\sum_{|w|\leq r} f_w\big(W^X_w(X)-W^0_w(S)\big)\right\|
             \leq C_r\delta\left(\sum_{|w|\leq r}|f_w|^2\right)^{1/2}
\]
for every $r$ and every coefficient vector $f$, with $C_r$ independent of $N,E$.
\end{lem}
\begin{proof}
By the estimates in the proof of Theorem~\ref{real} we have $M\leq C\delta$ and $M\leq1/400$. Take $J=\emptyset$ in Theorem~\ref{finite} and use its isomorphism to place the semicircular generators in $C^*(X)$. In the notation of that proof the difference is
\[
 P_1(f)(X)-P_0(f)(S)=P_0\big((U(0,1)-1)f\big)(S).
\]
The same estimate as for a single letter, using Lemma~\ref{est} and the ordered series with a loss of radius $4$, gives
\[
 \|P_1(f)(X)-P_0(f)(S)\|
 \leq |(U(0,1)-1)f|_5
 \leq \sum_{l\geq1}\left(\frac{99eM}{4}\right)^l|f|_9 .
\]
This proves the assertion since $|f|_9\leq(\sum_{j=0}^r81^j)^{1/2}\|f\|_2$.
\end{proof}

The Wick polynomials of all lengths form an orthonormal basis in the semicircular $L^2$-space, by the noncrossing pairing formula. Thus the unit ball in the definition of $\varepsilon_r$ consists exactly of the polynomials
\[
 P=\sum_{|w|\leq r}f_w W^0_w,\qquad \sum_w |f_w|^2\leq1.
\]
To compare the values of the same polynomial at $X$ and at $S$ we must still compare $W^0_w(X)$ with $W^X_w(X)$.

\begin{thm}\label{quartic}
Let $X_e=\sqrt N\,u_e$ on a nonempty set $E$ with $D\leq10^{-7}N$. For an absolute constant $C$ we have
\[
 \frac D{2N}\leq\varepsilon_2(E)\leq\varepsilon_3(E)\leq C\frac DN,
 \qquad
 \kappa\leq\varepsilon_4(E)\leq\kappa+C\frac DN .
\]
In particular $\varepsilon_2(E)\asymp D/N$ and $\varepsilon_4(E)\asymp\sqrt R/N$. For a square of side $k$ with $k/\sqrt N\to t<\infty$ we have $\varepsilon_2(E)\to0$ and $\varepsilon_4(E)\to\sqrt2\,t^2$.
\end{thm}
\begin{proof}
Choose the $D$ marks on a row or column of maximal degree, say $e_1,\ldots,e_D$, and take
\[
 P=\frac1{\sqrt D}\sum_{i=1}^D(x_{e_i}^2-1).
\]
We have $\|P(S)\|_2=1$. The row formula in the proof of Proposition~\ref{four} gives
\[
 \|P(X)\|_2^2=1-\frac{D+1}{N+1}=\frac{N-D}{N+1}.
\]
Thus for every $S$ the operator norm of the difference is at least $1-\sqrt{(N-D)/(N+1)}\geq D/(2N)$.

Since the covariance is the identity and the odd cumulants vanish, we have $W^0_w=W^X_w$ through degree $3$, as polynomials. In degree $4$ the recursion gives
\[
 W^0_w=W^X_w+K_w .
\]
For the family in Lemma~\ref{compare} we therefore pay at most $C\delta$ through degree $3$, and at most $C\delta+\kappa$ through degree $4$, by Cauchy-Schwarz.

Conversely, take $f_w=\bar K_w/\kappa$ in degree $4$ and zero elsewhere. For every $S$ we have
\[
 \tau(P(X)-P(S))=\sum_{|w|=4} f_w K_w=\kappa,
\]
since every Appell word of positive length has trace zero in its own law. This proves the lower bound. Now use Lemma~\ref{rect} and $D^2\leq R$. For a square $d=k^2$, $D=k$, $R=k^4$, so the estimate for $(N^2-1)\kappa$ in that lemma gives the stated limit.
\end{proof}

Consider for instance a union of $k$ disjoint permutation matrices. We have $d=Nk$ and $D=k$, while $R\geq k^4$ by testing $AA^t$ on the constant vector. At $k=[\alpha N]$ with $0<\alpha\leq10^{-7}$, the quadratic error is bounded by $C\alpha$ and the quartic error grows at least linearly with $N$. The very same variables still generate a semicircular algebra.

What happens in degree $6$? Write $W_w=W^X_w(X)$. Since the odd cumulants vanish, the defining inverse for the Appell polynomials gives
\[
 \begin{split}
 W^0_{abcdef}(X)=W_{abcdef}+K_{abcdef}
     &+K_{abcd}W_{ef}+K_{bcde}X_aX_f\\
     &+K_{cdef}W_{ab}.
 \end{split}
\]
The term in the middle, where we have one letter on either side of the fourth cumulant, makes all the difference. Taking the trace gives
\[
 \tau(W^0_{abcdef}(X))=K_{abcdef}+\delta_{af}K_{bcde}.
\]
Thus the fourth cumulant now appears with a factor whose Euclidean norm is $\sqrt d$. We can see this effect on the diagonal without using transport.

\begin{prop}\label{diagonaltest}
Take $X_i=\sqrt N\,u_{ii}$ for $1\leq i\leq N$, with $N\geq2$. The polynomial
\[
 P_N=\frac1N\sum_{i,j=1}^N W^0_{ijjjji}
\]
has semicircular $L^2$-norm one, and
\[
 \tau(P_N(X))=-\frac{2(N-1)(N^2+N-4)}{(N+1)(N^2-2)}.
\]
In particular its expectation differs from the semicircular one by an amount tending to $2$.
\end{prop}
\begin{proof}
The $N^2$ words are distinct. This gives the normalization. For the limit alone we can use $K_{jjjj}=-2/(N+1)$ and Theorem~\ref{linearbound}. Indeed the one-letter cut of $K_6$ has rank at most $N$, so that
\[
 \left|\tau(P_N(X))+\frac{2N}{N+1}\right|\leq
 \|K_6\|_2\leq\sqrt N\,\gamma(K_6)=O(N^{-3/2}).
\]
For the exact value use the integration formula on $6$ points. List the noncrossing pairings by giving equal digits to paired points, in the order
\[
 112233,\quad112332,\quad122133,\quad122331,\quad123321.
\]
The Gram matrix $G$ has entries $N^{|p\vee q|}$. For $i=j$ all pairings are allowed, and for $i\ne j$ only the last $2$ are allowed. Thus $\tau(X_iX_j^4X_i)=N^3v^tG^{-1}v$, with $v$ the corresponding indicator. Inverting gives
\[
 \tau(X_iX_j^4X_i)=
 \begin{cases}
 \displaystyle\frac{N^2(5N-7)}{(N+1)(N^2-2)}& (i=j),\\[6pt]
 \displaystyle\frac{N^2(2N^2-2N-1)}{(N^2-1)(N^2-2)}& (i\ne j).
 \end{cases}
\]
For equal indices the Wick word is $X_i^6-5X_i^4+6X_i^2-1$. For distinct indices it is $X_i(X_j^4-3X_j^2+1)X_i$. Substituting $\tau(X_i^4)=2N/(N+1)$ and $\tau(X_i^2X_j^2)=N^2/(N^2-1)$ for $i\ne j$ and summing gives the result.
\end{proof}

The program {\tt quantitative.py} also checks this computation. In higher degrees we can put more letters on either side of the fourth cumulant. We now show that the contribution with equally many letters on both sides gives the leading term of the operator norm error.

\begin{thm}\label{higher}
Fix $m\geq3$. For nonempty sets $E$ of $d$ positions with $\delta=D/N\leq10^{-7}$ we have
\[
 \varepsilon_{2m}(E)=d^{(m-2)/2}\kappa
       \left(1+O_m(\delta+d^{-1/2})\right).
\]
The constant depends only on $m$. In particular the ratio tends to one if $d\to\infty$ and $D/N\to0$.
\end{thm}
\begin{proof}
Write $W$ for the Appell series at $X$, $W^0$ for the Wick series evaluated at $X$, and put $H=\sum_{|w|\geq4}K_w z_w$. By the defining inverses we have
\[
 W^0=(W^{-1}-H)^{-1}
    =W+WHW+WHWHW+\ldots .
\]
We work through degree $2m$, so all sums are finite. On pairing the coefficients of $W$ with $f$ of Euclidean norm at most one, the cost of replacing $W$ by the Wick series evaluated at $S$ is at most $C_m\delta$, by Lemma~\ref{compare}.

We estimate the other terms as maps from the Euclidean coefficient space to $C^*(X)$. Fix $q\geq1$ factors $H$ of degrees $2j_1,\ldots,2j_q$ with $j_i\geq2$, and write $J=\sum_i j_i$. Suppose the $q+1$ intervening and exterior Appell words have prescribed lengths of sum $h\leq2m-2J$. The contractions with the cumulants on their own sets of indices cost at most
\[
 \prod_{i=1}^q\|K_{2j_i}\|_2
       \leq C_m d^{q/2}\delta^{J-q}.
\]
Indeed the cut with one letter on the left has rank at most $d$. Its Hilbert-Schmidt norm is the Euclidean norm of the tensor, so we can use Theorem~\ref{linearbound}.

To multiply the remaining words apply Lemma~\ref{product} from left to right. At each step we contract a suffix of length $a$ with a prefix of length $b$ using the array $\big(\tau(W_p W_{q'})\big)_{p,q'}$. By Lemma~\ref{est} its operator norm is at most $2^{a+b}$. As a scalar functional on all $a+b$ indices its norm is the Hilbert-Schmidt norm, at most
\[
 2^{a+b}d^{\min(a,b)/2}.
\]
The indices consumed at the different steps are disjoint, and the remaining indices form a single Appell word. Evaluating it costs at most $4^h$ by Lemma~\ref{est}. Since the sum of the minima is at most $[h/2]$, the total bound including the cumulants is
\[
 C_m d^{(m-J+q)/2}\delta^{J-q}.
\]
There are only boundedly many choices in terms of $m$. Put $L=d^{(m-2)/2}\kappa$. For $J-q\geq2$ this last bound is at most $C_m\delta L$, since $\delta\leq C\kappa$.

It remains to consider a single fourth cumulant. Here we retain its exact norm $\kappa$. For a contribution of order $L$ we need $\min(a,b)=m-2$. This uses every remaining index and requires the word to have length $2m$, with the cumulant exactly in the middle. All other terms are bounded by $C_m L/\sqrt d$.

The exceptional term is scalar. On writing $w=plq'$ with $|p|=|q'|=m-2$ and $|l|=4$, its coefficient array is
\[
 B_w=K_l\,\tau(W_pW_{q'}).
\]
Up to reversal on the first word the second factor is the Gram matrix in degree $m-2$. This matrix differs from the identity in operator norm by at most $C_m\delta$. Indeed in the partition formula of Lemma~\ref{product} every block meets both words. The unique pairing gives the identity, and every other contributing partition uses at least one cut of order $4$ or higher. By Theorem~\ref{linearbound} this costs $O_m(\delta)$, with the other factors bounded as in Lemma~\ref{est}. Passing to the Hilbert-Schmidt norm gives
\[
 \|B\|_2=\kappa\,d^{(m-2)/2}(1+O_m(\delta)).
\]
These estimates give the upper bound since the original $C_m\delta$ error is at most $C_mL/\sqrt d$ for $m\geq3$.

For the lower bound take $f_w=\bar B_w/\|B\|_2$ in degree $2m$ and zero elsewhere, with the lower bound trivial if $B=0$. Take the trace at $X$ and at any admissible $S$. The term $W$ and the Wick polynomial at $S$ have trace zero. The exceptional term gives $\|B\|_2$, and the absolute value of all the remaining contributions together is at most $C_m(\delta+d^{-1/2})L$. This proves the assertion.
\end{proof}

What about odd degrees? Since $\varepsilon_r$ increases with $r$, we only need an upper bound.

\begin{prop}\label{odd}
Fix $m\geq2$. For nonempty sets $E$ of $d$ positions with $\delta=D/N\leq10^{-7}$ we have
\[
 \varepsilon_{2m}(E)\leq\varepsilon_{2m+1}(E)\leq C_m d^{(m-2)/2}\kappa ,
\]
with a constant depending only on $m$.
\end{prop}
\begin{proof}
The unit ball in the definition increases with the degree, which gives the first inequality. For the second one repeat the proof of Theorem~\ref{higher} through degree $2m+1$, with the family $S$ of Lemma~\ref{compare}. The term $W$ costs at most $C_m\delta$, and $\delta\leq C\kappa$ by Proposition~\ref{four}. For $q$ factors $H$ of total degree $2J$ the remaining words have total length $h\leq2m+1-2J$. The sum of the minima is at most $[h/2]\leq m-J$, so the bound
\[
 C_m d^{(m-J+q)/2}\delta^{J-q}
\]
is unchanged. With $L=d^{(m-2)/2}\kappa$ this is at most $C_m\delta L$ when $J-q\geq2$. For a single fourth cumulant retain its norm $\kappa$, which gives at most $C_m d^{[h/2]/2}\kappa\leq C_mL$. There are boundedly many choices.
\end{proof}

In degree $2m+1$ the fourth cumulant can stand between words of lengths $m-2$ and $m-1$, in either order. These terms have order $L$ and leave one letter after the contractions. They are not scalar, so the trace no longer determines the constant.

We obtain a criterion which makes no initial assumption on the number of marks. Recall that $\varepsilon_r$ measures uniform approximation with the prescribed generators. The existence of an abstract isomorphism by itself has no such requirement.

\begin{cor}\label{threshold}
For arbitrary nonempty sets $E=E_N$ of positions, as $N\to\infty$ we have
\[
 \begin{split}
 \varepsilon_2(E)\to0&\ \Longleftrightarrow\ \varepsilon_3(E)\to0\ \Longleftrightarrow\ D=o(N),\\
 \varepsilon_{2m}(E)\to0&\ \Longleftrightarrow\ \varepsilon_{2m+1}(E)\to0\ \Longleftrightarrow\ d^{m-2}R=o(N^2)
 \end{split}
\]
for every fixed $m\geq2$. For a square of side $k$ the latter condition reads $k=o(N^{1/m})$.
\end{cor}
\begin{proof}
The maximal row or column test in Theorem~\ref{quartic} requires no smallness assumption. Thus convergence forces $D/N\to0$. Conversely, under this condition the estimates of that theorem apply eventually. This settles the first equivalence and the case $m=2$.

For $m\geq3$, the condition $d^{m-2}R=o(N^2)$ also implies $D/N\to0$, since $D^2\leq R$. With $D/N\to0$ and $d\to\infty$ the equivalence follows from Theorem~\ref{higher} and Lemma~\ref{rect}. On subsequences with bounded $d$ both conditions hold, by the upper estimate and $R\leq d^2$. This proves the equivalence by passing to subsequences. For a square we have $d^{m-2}R=k^{2m}$.

In odd degrees one implication holds by monotonicity. For the other one, either condition on the right gives $D/N\to0$, and then the upper bounds of Theorem~\ref{quartic} and Proposition~\ref{odd} apply eventually, with $\kappa\asymp\sqrt R/N$.
\end{proof}

Here are $2$ examples where we can compute the limit at the critical size. For a square with $k/N^{1/m}\to t$ and $0<t<\infty$, we have
\[
 \varepsilon_{2m}(E)\to\sqrt2\,t^m,\qquad m\geq2.
\]
Indeed $\kappa\sim\sqrt2\,k^2/N$ by Lemma~\ref{rect}. For the full diagonal we have instead $d=R=N$, $D=1$ and $\kappa\sim2/\sqrt N$. Thus
\[
 \varepsilon_4(E)\to0,\qquad \varepsilon_6(E)\to2 .
\]
This happens even though we can make the sum of the squared operator norm errors on the individual generators tend to zero, as in \cite{sparse}. The trace of the polynomial in Proposition~\ref{diagonaltest} already gives the full limiting error in degree $6$.

We conclude by returning to the mixed Gaussian systems. For $Q$ of size $d$ write $\varepsilon_r(Q)$ for the same infimum with $X^Q$ in place of $X$. Put $\|Q\|_{HS}^2=\sum_{ij}|q_{ij}|^2$.

\begin{cor}
For real symmetric matrices $Q$ with $\max|q_{ij}|<1$, as $d\to\infty$ we have
\[
 \varepsilon_{2m}(Q)\to0\quad\Longleftrightarrow\quad
 d^{(m-2)/2}\|Q\|_{HS}\to0
\]
for each fixed $m\geq2$. In particular for $q_{ij}=q$ the condition is $d^{m/2}|q|\to0$.
\end{cor}
\begin{proof}
The fourth cumulant is $\delta_{ik}\delta_{jl}q_{ij}$, of Euclidean norm $\kappa=\|Q\|_{HS}$. Testing the trace on Wick words of degree $4$ gives $\varepsilon_4(Q)\geq\kappa$ without any smallness assumption. Thus in either direction we can assume that $\eta=\max_i(\sum_j|q_{ij}|^2)^{1/2}\leq\kappa$ tends to zero.

By Lemma~\ref{qbound} we have $M=O(\eta)$ and $\gamma(K_{2j})=O_j(\eta^{j-1})$. The proof of Lemma~\ref{compare} then applies with $\eta$ in place of $\delta$, giving $\varepsilon_4(Q)\leq\kappa+C\eta$ as in Theorem~\ref{quartic}. For $m\geq3$ these cut estimates, identity covariance, vanishing odd cumulants and $\eta\leq\kappa$ are all that was used in the proof of Theorem~\ref{higher}. Thus
\[
 \varepsilon_{2m}(Q)=d^{(m-2)/2}\kappa
       \left(1+O_m(\eta+d^{-1/2})\right).
\]
This proves the equivalence. For constant $q$ we have $\kappa=d|q|$.
\end{proof}

\section{Projective coefficients}

Let $A_1,\ldots,A_d$ and $B_1,\ldots,B_e$ be Hilbert-Schmidt orthonormal families of Hermitian matrices of size $N$. Put
\[
 D_A=\left\|\sum_i A_i^2\right\|,\quad
 D_B=\left\|\sum_j B_j^2\right\|,\quad
 Y_{ij}=\sum_{abch} A_i(a,b) B_j(c,h) Z_{ac} Z_{bh}.
\]
Taking adjoints and interchanging $a,b$ and $c,h$ shows that the $Y_{ij}$ are self-adjoint. These are linear functions on the tensor square of the fundamental matrix. Their estimates will involve $D_AD_B$, without replacing either number by its maximum with one.

We need a fact about $3$ pairings. Let $\rho=(12)(34)\ldots(2n-1,2n)$. For a partition $\sigma$ of $2n$ with $s$ even-sized blocks and no other blocks, suppose $\sigma\vee\rho=1_{2n}$. Take pairings $p,q\leq\sigma$. All joins in the next lemma are ordinary joins. Write
\[
 l=l(p,q),\qquad k_p=l(p,\rho),\qquad k_q=l(q,\rho).
\]

\begin{lem}\label{euler}
The exponent obtained by adding the exponents of Proposition~\ref{old} over the blocks of $\sigma$ satisfies
\[
 n-2s+l\geq k_p+k_q-2
\]
for every such choice of the $3$ pairings.
\end{lem}
\begin{proof}
Put $c=|p\vee q\vee\rho|$, using the number of blocks. Starting from the $l$ blocks of $p\vee q$, we need $l-s$ identifications to get $\sigma$. After adjoining $\rho$ the same identifications leave a single block. Thus $c\leq l-s+1$.

Take $2n$ triangles with their vertices colored in $3$ colors. Glue the sides opposite the first color in pairs according to $p$, preserving endpoint colors, and do the same for $q,\rho$ at the other colors. Each vertex link is an alternating cycle, so we obtain closed surfaces, possibly nonorientable. There are $c$ components, $2n$ faces, $3n$ edges and $k_p+k_q+l$ vertices. The Euler characteristic gives
\[
 k_p+k_q+l-n\leq2c\leq2(l-s+1),
\]
which proves the assertion.
\end{proof}

We will also need the position of the legs in the cycles with $\rho$. For a noncrossing pairing $p$ collapse every pair of $\rho$ to one point. The cycles of $p,\rho$ are noncrossing polygons on these points. Indeed their edges can be drawn in the disc without crossings, and a simple polygon on points in convex position must visit them in cyclic order. A singleton and a double edge have the same convention. Hence a cyclic cut on the $n$ collapsed points makes just $2$ changes of side on each mixed cycle. The program {\tt euler.py} checks the lemma for $n\leq4$ and this property for $n\leq6$.

\begin{thm}\label{project}
For $N\geq4$ and $n\geq3$ the projective coefficients satisfy
\[
 \gamma(K_n(Y))\leq 3072^n(D_AD_B)^{(n-2)/2}.
\]
The bound holds simultaneously in the $2$ sizes of the families.
\end{thm}
\begin{proof}
The formula of Nica and Speicher \cite{ns} for cumulants of products retains the partitions $\sigma\in NC(2n)$ with $\sigma\vee\rho=1_{2n}$. Indeed collapsing adjacent pairs in a noncrossing partition gives a noncrossing partition, so the ordinary join suffices here. Only even-sized blocks contribute. In each block use Proposition~\ref{old} and combine the pairings into $p,q$. For fixed $\sigma$ the coefficients $c_{pq}$ therefore satisfy
\[
 \sum_{pq}N^{n-2s+l(p,q)}|c_{pq}|\leq 12^n 4^{2n}=192^n .
\]

On the row side each cycle of $p,\rho$ of length $2r$ gives a trace of $r$ matrices $A_i$. Read the cycle in either direction, transposing a matrix when its indices occur in reverse order. For a fixed cut let $t_p$ be the number of these cycles visiting both sides. By the polygon observation and Lemma~\ref{cycle} the total cost is at most
\[
 N^{(k_p-t_p)/2}D_A^{(n-k_p-t_p)/2}.
\]
Indeed a mixed cycle has exactly $2$ runs and costs $D_A^{(r-2)/2}$ also for $D_A<1$. There is the identical column estimate with $q,B$. Since we use both indices of each $Y_{ij}$ on the same side of the cut, the matrices are tensor products up to permutations.

Use Lemma~\ref{euler} to pay $N^{1-k_p}$ on the row side and $N^{1-k_q}$ on the column side out of the coefficient. The row estimate becomes
\[
 D_A^{(n-2)/2}(ND_A)^{1-(k_p+t_p)/2}\leq D_A^{(n-2)/2}
\]
because $ND_A\geq d\geq1$ and $k_p+t_p\geq2$. The column estimate works in the same way. Multiplying, using the coefficient sum and counting at most $16^n$ choices of $\sigma$ proves the result.
\end{proof}

The covariance has a particularly simple form. Write $a_i=Tr A_i$, $b_j=Tr B_j$. Here $a,b$ are real column vectors.

\begin{prop}
We have $\tau(Y_{ij})=a_i b_j$ and
\[
 K_2(Y)=\frac{N^2}{N^2-1}
 \left(1_d-\frac{aa^t}N\right)\otimes
 \left(1_e-\frac{bb^t}N\right).
\]
In particular the covariance is scalar for $2$ traceless families.
\end{prop}
\begin{proof}
The first formula follows from covariance of $Z$. In the fourth moment of $Z$ the pairing $(12)(34)$ gives $aa^t$ on the rows and $(14)(23)$ gives the identity by $Tr(A_iA_j)=\delta_{ij}$. The columns give $bb^t$ and the identity. The normalized inverse Gram matrix has diagonal $N^2/(N^2-1)$ and off-diagonal $-N/(N^2-1)$. Subtract $aa^t\otimes bb^t$ and factor.
\end{proof}

The program {\tt projective.py} checks this formula by integration, and computes the cumulants of orders $3,4$ at all cuts. We now have a general theorem on rectangular pieces of the projective representation. In the following the constant is absolute and can be decreased from line to line.

\begin{thm}\label{projalg}
Suppose $\|a\|_2^2,\|b\|_2^2\leq N/2$. For $D_AD_B\leq c$ with $c>0$ sufficiently small we have
\[
 C^*(Y)\simeq\mathcal S_{de},\qquad W^*(Y)\simeq L(F_{de}).
\]
The same conclusion, with the corresponding number of variables, holds for any linearly independent real combinations of the $Y_{ij}$.
\end{thm}
\begin{proof}
The eigenvalues of the covariance are at least $1/4$. Center and multiply by the inverse square root, at cost at most $2$ on each leg. Higher cumulants do not see centering. With $C=6144$, Theorem~\ref{project} gives
\[
 M\leq C^2\sum_{k\geq1}(16 C\sqrt{D_AD_B})^k .
\]
Choose $c$ so that this is at most $1/400$. For a subspace take orthonormal combinations of the normalized system spanning the requested centered linear forms. Their cuts are compressions. We conclude by Theorem~\ref{finite}.
\end{proof}

\section{Compressed Grassmannians}

Consider the free frame formed by the first $b$ columns of $u$. Its Gram matrix on the row side is the projection $p=uP_b u^t$, where $P_b$ is the ordinary coordinate projection. Let $q$ be the upper left corner of size $a$. Writing $p$ in blocks we have
\[
 p=\begin{pmatrix}q&r\\ r^*&s\end{pmatrix},\qquad q-q^2=rr^*.
\]
Thus the projection equation involves the missing block $r$. What can we say about the entries of $q$ alone?

\begin{thm}
For $1\leq b<N$ and $1\leq a\leq c\min(b,N-b)$ we have
\[
 C^*(p_{ij}\mid i,j\leq a)\simeq\mathcal S_{a^2},\qquad
 W^*(p_{ij}\mid i,j\leq a)\simeq L(F_{a^2}).
\]
Here $c>0$ is absolute. Both assertions hold for the free unitary matrix as well, using $p=vP_bv^*$.
\end{thm}
\begin{proof}
We may assume $b\leq N/2$ by passing to the complementary projection and permuting the columns. For $A$ take a Hermitian orthonormal basis of the $a\times a$ corner. Explicitly we have the diagonal units and
\[
 (E_{kl}+E_{lk})/\sqrt2,\qquad i(E_{kl}-E_{lk})/\sqrt2
\]
for $k<l$. The sum of the squares is $a P_a$ and the squared norm of the trace vector is $a$. On the other side take the single matrix $B=P_b/\sqrt b$, with $D_B=1/b$ and squared trace $b$. Thus $D_AD_B=a/b$. The variables of Theorem~\ref{projalg} are the self-adjoint coordinates of the corner multiplied by $N/\sqrt b$, with a possible sign on imaginary parts. They generate its algebra. In the model $v=zu$ the new projection is $zpz^*$, which proves the last assertion.
\end{proof}

In particular we can take $b=[N/2]$ and let $a$ grow proportionally to $N$. Let us now ask how the algebra just computed sits inside the Haar algebra. Write $G_r^+=O_r^+$ or $U_r^+$, use $w=u$ or $v$ accordingly, set $p=wP_bw^*$ and put
\[
 C=W^*(p_{ij}\mid i,j\leq a),\qquad
 B=W^*(w_{il}\mid i\leq a,\ l\leq b),\qquad M=L^\infty(G_N^+).
\]
We have the inclusions
\[
 C\subset D\subset B\subset M,\qquad D=B^{G_b^+},
\]
where the action on the right rotates the first $b$ columns. In the orthogonal case, for $a\geq2$, $b\geq2$ and $\max(a,b)\leq10^{-7}N$, combine Theorem~\ref{real} and Proposition~\ref{sym} with Theorem 8.3 of \cite{aspects} to obtain $D\simeq L(F_\infty)$ and $B\simeq L(F_{ab})$. Transporting the frame need not transport its Gram matrix to the Gram matrix of the new generators.

In Theorem 8.6 of \cite{aspects} we used $3$ rows and a bound on $ab$. Here $2$ rows suffice, with no bound on $ab$. We adapt the spectral gap argument of \cite{aspects} to $4$ coefficients of length $2$.

\begin{thm}\label{fourgap}
Suppose $h=\min(b,N-b)\geq400$. With $d_2=N^2-1$ put
\[
 Z_{ij}=\frac{\sqrt{d_2}}{\sqrt{b(1-b/N)}}(p_{ij}-b\delta_{ij}/N).
\]
For $x\in L^2(M)$ orthogonal to the constants we have
\[
 \left(\sum_{i=1}^2\sum_{j=1}^2\|[Z_{ij},x]\|_2^2\right)^{1/2}\geq\frac15\|x\|_2.
\]
Thus for $2\leq a\leq N$ we have $C'\cap M=\mathbb C$, and every intermediate algebra between $C$ and $M$, including the endpoints, is a full factor.
\end{thm}
\begin{proof}
We start with $O_N^+$. Recall the tensor model in \cite{aspects}. On tensor powers of $H=\mathbb C^N$ let $T_i$ contract positions $i,i+1$ by $e_j\otimes e_k\to\delta_{jk}$. Write $F_n$ for the orthogonal projection onto their common kernel $H_n$ in $H^{\otimes n}$, carrying the irreducible $u_n$. With $d_n=\dim H_n$ we have
\[
 d_0=1,\quad d_1=N,\quad d_{n+1}=Nd_n-d_{n-1},\quad
 d_{n-1}/d_n<q=\frac{2}{N+\sqrt{N^2-4}}.
\]
Write $\mathcal K_n$ for the coefficient space of $u_n$, identified isometrically with $H_n\otimes H_n$ in real bases by multiplying the matrix entries by $\sqrt{d_n}$. In $\mathcal K_2$ our $4$ vectors are $f_{ij}\otimes g$, where, identifying matrices with tensors, we have
\[
 f_{ij}=F_2(e_i\otimes e_j),\qquad
 g=\frac{P_b-bI/N}{\sqrt{b(1-b/N)}},\qquad
 \|g\|_2=1,\quad \|g\|\leq h^{-1/2}.
\]
Here $\|\cdot\|_2$ on matrices is Hilbert-Schmidt and $\|\cdot\|$ is the operator norm. Multiplication on either side sends $\mathcal K_n$ into the spaces of lengths $n+2,n,n-2$, omitting the unavailable summands. For a real isometric intertwiner $V:H_m\to H_2\otimes H_n$ the component of left multiplication in $\mathcal K_m$ is
\[
 \sqrt{d_2d_n/d_m}\ V^*(f_{ij}\otimes\cdot)\otimes V^*(g\otimes\cdot).
\]
Indeed we decompose the tensor product coefficient on both legs. Right multiplication reverses the order of the factors.

For the length $n+2$ part use the maps
\[
 A_t\xi=F_{n+2}(t\otimes\xi),\qquad
 R_t\xi=F_{n+2}(\xi\otimes t),\qquad \xi\in H_n.
\]
Writing $ij$ for $f_{ij}$ in the subscripts, the $4$ maps are
\[
 \lambda_n(A_{ij}\otimes A_g-R_{ij}\otimes R_g),\qquad
 \lambda_n^2=\frac{d_2d_n}{d_{n+2}}\in[1-N^{-2},(1+q^2)^2].
\]
The highest summand uses the ordinary tensor inclusion. The bounds follow from $1/q<d_{l+1}/d_l\leq N$.

For $t\in H_2$ we have
\[
 A_t^*A_t\geq (\|t\|_2^2-q(1+q^2)\|t\|^2)I,
\]
and likewise on the right. To recall the estimate, the projection recursion with $P=1\otimes F_{m-1}$ reads
\[
 F_m=P-(d_{m-2}/d_{m-1})PT_1^*T_1P.
\]
First project the last $n+1$ legs of $t\otimes\xi$. This costs at most $q\|T_2(t\otimes\xi)\|^2$ in squared norm. For the next projection $T_1(t\otimes\xi)=0$, and applying $T_1$ to the correction costs at most $q\|T_2(t\otimes\xi)\|$, since $T_1T_2^*=1$ and the projection on the last $n$ legs commutes past $T_1$. This gives the estimate, using $\|T_2(t\otimes\xi)\|\leq\|t\|\|\xi\|$. At $n=0$ there is no loss.

Thus each of the maps for $f_{ij},g$ has squared lower bound $1-\epsilon$, with $\epsilon=N^{-1}+q(1+q^2)<0.003$. For $n\geq1$ we also have
\[
 \left\|\sum_{i=1}^2\sum_{j=1}^2 A_{ij}^*R_{ij}\right\|\leq1+4\epsilon.
\]
Indeed we may use the raw tensors $e_i\otimes e_j$ before projecting, since the discarded cup is killed by $F_{n+2}$. Omitting this last projection in the scalar product costs at most $\epsilon$ per term by Cauchy-Schwarz on the discarded parts. Without projection the sum moves the first $2$ letters to the end if both are in $\{1,2\}$, giving zero otherwise, followed by compression to $H_n$. At $n=1$ it is the projection onto the first $2$ coordinates. Since $\|A_g^*R_g\|\leq1$, the length increasing column has lower bound
\[
 \left[2(1-N^{-2})\big(4(1-\epsilon)^2-1-4\epsilon\big)\right]^{1/2}>2.43
\]
on the orthogonal complement of the constants, since distinct lengths have orthogonal images.

For the length decreasing part take adjoints, interchanging $i,j$ since $Z_{ij}^*=Z_{ji}$. The row of the $4$ increasing maps on the left has norm at most $1+q^2$, by orthogonality of the raw tensors before projection. The same holds on the right. Thus the decreasing column has norm at most $2(1+q^2)<2.001$.

For the remaining part, $n\geq1$, the intertwiner
\[
 W=(F_2\otimes F_n)T_2^*|_{H_n}:H_n\to H_2\otimes H_n
\]
satisfies $W^*W=s_n I$ by irreducibility. Before projection the squared norm on a unit vector is $N$. The loss from $F_2$ is $1/N$ since $T_1T_2^*=1$. The last $n-1$ legs already belong to $H_{n-1}$, so the loss from $F_n$ is at most $q$ by the recursion and $T_3T_2^*=1$, with zero loss for $n=1$. The projections commute, hence $s_n\geq N-1/N-q$. By the fusion rules $W/\sqrt{s_n}$ gives the unique copy of $u_n$ in $u_2\otimes u_n$. Its adjoint on $t\otimes\xi$ gives $F_nT_2(t\otimes\xi)/\sqrt{s_n}$ for $t\in H_2$. Applying this on both coefficient legs bounds the length preserving part of left multiplication by
\[
 \sqrt{d_2}\,\|f_{ij}\|\|g\|/s_n\leq\sqrt{d_2}/(s_n\sqrt h).
\]
Reversal gives the same estimate on the right. The middle column thus has norm at most $4\sqrt{d_2}/((N-1/N-q)\sqrt h)<0.201$. The triangle inequality now gives $2.43-2.001-0.201>1/5$.

For $U_N^+$ write $v=zu$ in the free product of $M_O=L^\infty(O_N^+)$ with $L(\mathbb Z)$, with $z$ the canonical unitary. We first keep the orthogonal $Z_{ij}$ and extend the estimate to this free product. By grouping reduced words according to the part beginning and ending in the second algebra, the extra space is a sum of copies of $L^2(M_O)\otimes L^2(M_O)$, with left and right multiplication on the first and second factors.

Use total length on $\mathcal K_m\otimes \mathcal K_n$. The separate increasing columns have the same lower bounds, now allowing length zero on either leg. For the cross term write $L_{ij}^+,R_{ij}^+$ for the increasing parts of left and right multiplication on $L^2(M_O)$. Then
\[
 \left\|\sum_{i=1}^2\sum_{j=1}^2(L_{ij}^+)^*\otimes R_{ij}^+\right\|\leq(1+q^2)^2,
\]
by applying the adjoint of the left row and then the right row. This gives the same lower bound $2.43$, and the other $2$ estimates are unchanged. Conjugate by $z$ and restrict to the algebra generated by $v$, since the new projection is $zpz^*$. Finally the inequality makes every central sequence in an intermediate algebra asymptotically scalar and gives the relative commutant assertion as well.
\end{proof}

The program {\tt gap.py} tests the inequalities of the above proof for $N\leq5$ and evaluates the $3$ constants. We now compare the number of column tensors coming from the projection with the number coming from arbitrary noncrossing pairings.

\begin{thm}
For $2\leq a\leq N$ and $\min(b,N-b)\geq400$, all $3$ inclusions $C\subset D\subset B\subset M$ are irreducible and have infinite Jones index, in both the orthogonal and unitary cases.
\end{thm}
\begin{proof}
Irreducibility follows from the preceding result. Start with $O_N^+$ and let $C_0$ be generated by all the entries of $p$. In each space $\mathcal K_{2r}$ the coefficients of $C_0$ use at most one column vector, namely
\[
 F_{2r}P_b^{\otimes r},
\]
where $P_b$ is viewed as a tensor of length $2$. Indeed the column tensor for a product of $m$ entries is $P_b^{\otimes m}$. An adjacent contraction gives either $bP_b^{\otimes(m-1)}$ or $P_b^{\otimes(m-1)}$, using $P_b^2=P_b$. Output cups are killed by $F_{2r}$. The pairing description of the intertwiners gives the assertion by density, as in Theorem 8.6 of \cite{aspects}.

Take $n=4k$ and fix the alternating row tensor $\xi=e_1\otimes e_2\otimes\ldots\otimes e_1\otimes e_2\in H_n$. On each successive block of $4$ places choose either $(12)(34)$ or $(14)(23)$. For the resulting pairing $\pi$ let $\delta_\pi^{(b)}$ be the sum of basis tensors with indices in $\{1,\ldots,b\}$ equal along the pairs. The vectors $F_n\delta_\pi^{(b)}$ span a space $V$ of dimension $2^k$. Indeed set
\[
 t_j=e_j+i e_{b+j}\quad(j=1,2).
\]
All the bilinear contractions of these $2$ vectors vanish. Test against the tensors made from the words $1122$ or $1221$ in the $t_j$ on successive blocks. They belong to $H_n$, and the resulting matrix of scalar products is the identity.

For $\eta\in V$ let $x_\eta$ be the normalized coefficient of $u_n$ with row $\xi$ and column $\eta$, so $\|x_\eta\|_2=\|\eta\|$. Then $x_\eta\in D$. In fact we can erase $F_n$ on the column side in the tensor power since $F_n\xi=\xi$. This gives words in the block entries invariant under the column rotations by the noncrossing pairing rule.

The conditional expectations $E_{C_0}(x_\eta^*x_\zeta)$ lie in a space of dimension at most $n+1$. Indeed $\bar u_n\otimes u_n$ contains $u_0,u_2,\ldots,u_{2n}$ once each, with a prescribed row for our products. By left translation invariance $E_{C_0}$ acts on the column leg alone and keeps at most one column per summand.

Choose unit vectors $\eta$ successively, imposing $E_{C_0}(x_\eta^*x_\zeta)=0$ on each new vector $\zeta$ for each earlier $\eta$. These are at most $n+1$ linear conditions per previous choice. Thus we obtain at least $2^k/(n+1)$ mutually orthogonal right $C$-modules $\overline{x_\eta C}$ in $L^2(D)$, since $C\subset C_0$. Each has dimension
\[
 \tau(supp\,E_C(x_\eta^*x_\eta))\geq\|x_\eta\|^{-2},
\]
by the isometry $x_\eta c\to E_C(x_\eta^*x_\eta)^{1/2}c$ and the normalization in $2$-norm. Rapid decay, Theorem 4.9 of Vergnioux \cite{verg}, gives $\|x_\eta\|\leq P_N(n)$ for a polynomial independent of the unit vector. Thus $[D:C]\geq 2^k/((4k+1)P_N(4k)^2)$ for every $k$, as desired.

For $U_N^+$ use $zx_\eta z^*$, the same sums with alternating entries of $v$ and their adjoints. Every noncrossing pairing connects opposite parities, hence these elements belong to the unitary fixed algebra. The smaller algebra is exactly $zCz^*$ in terms of the orthogonal one, so the orthogonality and dimension estimates carry over.

Finally use the diagonal column grading, with $w_{ij}$ of degree $s_j$ in the free product of $N$ copies of $\mathbb Z_2$ or $\mathbb Z$, respectively. This comes from the diagonal quantum subgroup. The trace vanishes in nontrivial degree by Haar invariance, and the grading extends normally by trace preservation. The polar parts $r_j$ of $w_{1j}$ are unitaries of degree $s_j$, by absence of an atom at zero in \cite{bcz} and the model $v=zu$.

The algebra $D$ has trivial degree, so the powers of $r_1r_2$ give infinitely many orthogonal copies of $L^2(D)$ in $L^2(B)$. The degrees in $B$ belong to the subgroup generated by $s_1,\ldots,s_b$. The nonzero powers of $s_{b+1}s_1$ lie outside this subgroup, so the powers of $r_{b+1}r_1$ give infinitely many orthogonal copies of $L^2(B)$ in $L^2(M)$. This proves both remaining assertions.
\end{proof}

We can also prescribe the spectrum. Let $T$ be Hermitian with $Tr T=0$, $Tr(T^2)=1$. Set $h(T)=\|T\|^{-2}$, so $1\leq h(T)\leq N$.

\begin{cor}
For $a\leq c h(T)$ the $a\times a$ corner of $uTu^t$ generates a copy of $\mathcal S_{a^2}$. For $N\geq800$, $h(T)\geq400$ and $a\geq2$ it has spectral gap in the Haar algebra. Both assertions hold for $vTv^*$ as well.
\end{cor}
\begin{proof}
In Theorem~\ref{projalg} use the corner basis on the left and $T$ on the right, with $D_B=1/h(T)$. In Theorem~\ref{fourgap} replace $g$ by $T$. Only tracelessness, the $2$ norm bounds and $Z_{ij}^*=Z_{ji}$ for $Z_{ij}=\sqrt{d_2}(uTu^t)_{ij}$ were used. Free complexification again gives conjugation by $z$.
\end{proof}

For the projection itself the range $a\leq c\min(b,N-b)$ cannot be improved beyond the constant, in the following sense.

\begin{prop}\label{cornerrank}
For $a>\min(b,N-b)$ the $a^2$ self-adjoint coordinates of the corner $q$ do not have maximal free entropy dimension, in both the orthogonal and unitary cases.
\end{prop}
\begin{proof}
Let $x$ be the Hermitian matrix of size $a$ whose entries are distinct letters on the diagonal and $y_{kl}\pm iz_{kl}$ off the diagonal. Both $x$ and $1_a-x$ are full, since each of them is the identity at a real point. Let $A$ be the block of $w$ on the first $a$ rows and the first $b$ columns, and $B$ the block on the same rows and the remaining columns. Then
\[
 q=AA^*,\qquad 1_a-q=BB^* .
\]
As in the proof of Proposition~\ref{rank}, the first operator has a kernel when $a>b$ and the second one when $a>N-b$. We conclude by the result of \cite{msy}.
\end{proof}

In the cases computed by {\tt projective.py} the cuts of $K_3,K_4$ for the projective coefficients of the corner are at most $(a/b)^{1/2},a/b$ respectively, and close to these values for $a=b=2$ and $N=1024$. The following questions remain.

\begin{question}
For $b/N\to t\in(0,1)$, how large can $a/N$ be if the compressed projection still generates a free group factor? If $a/N\to s<\min(t,1-t)$, do the coordinates of the corner have finite free Fisher information for large $N$?
\end{question}

\section{Quantum reflection groups}

The entries of a magic unitary are projections. To look for a Gaussian system in this case we first change coordinates. The same change works for the quantum reflection groups
\[
 H_N^{s+}=\mathbb Z_s\wr_* S_N^+,\qquad s=1,2,\ldots,\infty ,
\]
where $\mathbb Z_\infty=\mathbb Z$. The first $2$ cases are $S_N^+,H_N^+$. We use the fundamental matrix $u$ and index its rows and columns by $\mathbb Z_N$. With $w=e^{2\pi i/N}$ put
\[
 Y_{ab}=\frac{\sqrt{d_s}}{N}\sum_{ij}w^{ai+bj}u_{ij},
 \qquad d_s=\begin{cases}N-1&s=1,\\N&s\geq2.\end{cases}
\]
For uniformity take both $a,b$ different from zero. We give the integration estimate because a fixed order estimate would not suffice for transport.

For a word of signs $\varepsilon=(\varepsilon_1,\ldots,\varepsilon_n)$, the signs $+1,-1$ mean the entry and its adjoint. Let $\mathcal P$ be the noncrossing partitions whose blocks have sign sum zero in $\mathbb Z_s$. The fixed vectors are spanned by the indicators $\delta_p$, $p\in\mathcal P$, by Theorem 6.3 of \cite{reflec}. For $s=\infty$ the same assertion follows also by comparison with finite $s>n$ and removal of balanced interval blocks. Use normalized vectors $N^{-|p|/2}\delta_p$ with $|p|$ the number of blocks.

\begin{lem}\label{magic}
There is an absolute $C$ such that for $N\geq16$ and $n\geq3$ we have
\[
 |K_n(Y_{e_1}^{\varepsilon_1},\ldots,Y_{e_n}^{\varepsilon_n})|
 \leq C^n N^{1-n/2}\,1_{\{\sum_i\varepsilon_i e_i=0\}} .
\]
The labels $e_i$ belong to $\mathbb Z_N^2$ and the constant is independent of $s$.
\end{lem}
\begin{proof}
Put $z=N^{-1/2}$. The normalized Gram matrix has entries $z^{d(p,q)}$ with
\[
 d(p,q)=|p|+|q|-2|p\vee q|.
\]
Here the join is in all partitions. Fatten $p$ by joining the right point of each position to the left point of its successor in the block. The number of loops for the fattenings of $p,q$ is $n-|p|-|q|+2|p\vee q|$. Indeed draw the blocks on opposite sides of the circle, with one edge for each position joining its $2$ blocks. A regular neighborhood of this plane bipartite graph has the indicated number of boundary curves by Euler characteristic. They are exactly the alternating loops. This is the Gram matrix correspondence of \cite{gram}.

If the total sign sum is nonzero the fixed space is zero, and so is the cumulant since no partition into balanced blocks is possible. Otherwise set $h_j=\sum_{i\leq j}\varepsilon_i$ in $\mathbb Z_s$, and color the left and right points of $j$ by $h_{j-1},h_j$. Fattening identifies $\mathcal P$ with all noncrossing pairings joining equal colors. Indeed fattening is a bijection before coloring, by following the successor cycles. Between successive positions of a balanced block the intervening blocks are balanced, giving equal colors. Conversely summing the color equalities around each successor cycle gives balance.

We can therefore apply Theorem 7.3 of \cite{sparse} to the color partition of the $2n$ points, with no bound on the number of colors. One restricts the pairing Gram matrix before inversion. The resulting inverse is the sum of tensor products of pairing cumulant matrices over noncrossing partitions respecting the colors. By Theorem 8.4 there, their entry sums are bounded by $12^n$ per partition for $|z|\leq1/4$. There are at most $16^n$ partitions. This gives analyticity and a bound $C_0^n$ for the sum of absolute entries on this disc, uniformly in $s$.

For any partition $\sigma$ of the original $n$ positions let $B_\sigma$ be the inverse obtained by restricting the original normalized Gram matrix to $p\leq\sigma$ before inversion, extended by zero. Write $C_\varepsilon$ for the sum of the $B_\pi$ over $\pi\in NC(n)$ weighted by $\mu(\pi,1_n)$. For such $\pi$ the inverse is the tensor product of the inverses on its blocks, with zero used in the unbalanced cases. The Catalan bounds on the number of partitions and on each M\"obius coefficient give an entry sum at most $C_1^n$ on the same disc. This matrix gives the cumulant expansion in the normalized vectors by noncrossing inversion.

We claim that the entry at $p,q$ vanishes to order at least $|p|+|q|-2$. Here are details of the connectedness argument. In the free product of copies of the group, assign one copy to each block of $\sigma$. The mixed Haar moment is a projection. Its range contains the normalized vectors for $p\leq\sigma$ by successively removing monochromatic balanced interval blocks.

Conversely the free moment-cumulant formula gives a sum over $\pi\in NC(n)$ refining $\sigma$, with tensor products of the corresponding $C$ matrices. Hence the range is contained in the same span. Comparing coefficients in this independent family identifies $B_\sigma$ with the latter sum. Independence follows from the pairing Gram matrix for small positive $z$, and the identities extend as rational identities from arbitrarily large integer $N$. We used here the free product Haar theorem of Wang \cite{wang}.

Ordinary partition inversion therefore gives
\[
 C_\varepsilon=\sum_\sigma\mu_P(\sigma,1_n)B_\sigma
\]
with $\mu_P$ the M\"obius function on all partitions. In the geometric series at zero only paths $p=p_0,\ldots,p_k=q$ of ordinary join $1_n$ survive. Neighboring vertices are different. The cost of the $i$-th step is
\[
 (|p_{i-1}|-|p_{i-1}\vee p_i|)+(|p_i|-|p_{i-1}\vee p_i|).
\]
The first terms sum to at least $|p|-1$ by following the successive joins, since adding $p_i$ to a coarser partition requires at most as many identifications. Reading backwards gives $|q|-1$ from the second terms. This proves the claim, including the path of length zero.

Finally the normalized vector for $p$ tested on the normalized signed row characters gives $z^{n-|p|}$ times the indicator of zero row sums on each block. The columns give the same formula with $q$. Thus the total signed label must vanish. Apply the maximum principle as in Proposition~\ref{old}, removing the powers $(4z)^{|p|+|q|-2}$, and use $d_s^{n/2}\leq z^{-n}$. The remaining power is
\[
 z^{-n}z^{n-|p|}z^{n-|q|}z^{|p|+|q|-2}=z^{n-2}.
\]
Absorbing the powers of $4$ in the exponential constant gives the estimate.
\end{proof}

The program {\tt fourier.py} computes these cumulants through order $6$ for $s=1,2,3,\infty$, and checks the formula of Proposition~\ref{third} below. We can now choose any set of frequencies with the elementary restriction excluding opposite frequencies. This avoids identifying a variable with the adjoint of another one in the real cases.

\begin{thm}
Let $E\subset(\mathbb Z_N-\{0\})^2$ satisfy $E\cap(-E)=\emptyset$ and $1\leq d=|E|\leq c N$. For an absolute $c>0$ the Fourier coefficients of $H_N^{s+}$ satisfy
\[
 C^*(Y_e\mid e\in E)\simeq\mathcal S_{2d},\qquad
 W^*(Y_e\mid e\in E)\simeq L(F_{2d})
\]
simultaneously for all $s=1,2,\ldots,\infty$.
\end{thm}
\begin{proof}
The means vanish and $\tau(Y_eY_f^*)=\delta_{ef}$, $\tau(Y_eY_f)=0$. For $s\geq2$ these follow from the balanced partitions on at most $2$ points. For $s=1$ the constant vector is absent in our Fourier directions and the remaining irreducible has dimension $N-1$, giving the stated normalization. Equivalently invert the Gram matrix of the singleton partition and the pair. Thus $\sqrt2 Re\,Y_e,\sqrt2 Im\,Y_e$ have identity covariance. The passage from the doubled list of variables and adjoints to this real list is unitary on the coefficient space and preserves the norms at every cut.

The signed labels are distinct. At a cut of sizes $k,n-k$, fixing the first $k$ letters leaves at most $(2d)^{n-k-1}$ choices on the other side, since the last label is forced by the sum. In the other direction the bound is $(2d)^{k-1}$. The row and column sum estimate for operator norms and Lemma~\ref{magic} give
\[
 \gamma(K_n)\leq C^n(2d/N)^{(n-2)/2}.
\]
Choose $c$ small enough to have $N\geq16$ and to sum the geometric majorant in Theorem~\ref{finite}.
\end{proof}

For example, take consecutive frequencies $(1,j)$ with $1\leq j\leq[cN]$. This gives a family of order $N$ even for the quantum permutation group.

For $S_N^+$ a rectangle of nonzero Fourier frequencies can therefore have area proportional to $N$, subject to the exclusion of opposite frequencies. This is the range of the method, as shown by the third cumulant.

\begin{prop}\label{third}
For $S_N^+$ with $N\geq4$ and frequencies $e,f$ such that all the components of $e,f,e+f$ are nonzero, we have
\[
 K_3(Y_e,Y_f,Y_{e+f}^*)=\frac{\sqrt{N-1}}{N-2}.
\]
Consequently $\gamma(K_3)\geq(k-1)\sqrt{N-1}/(N-2)$ for the square of frequencies $1\leq a,b\leq k$, when $2k<N$.
\end{prop}
\begin{proof}
The entries are self-adjoint, so $Y_g^*=Y_{-g}$. In the integration formula on $3$ points the sum over the rows for a partition $p$ is $N^{|p|}$ times the indicator of zero label sum on each block, in the first components. Under our assumption only the partition with one block survives, on the rows and on the columns. Thus the moment is
\[
 \frac{(N-1)^{3/2}}{N^3}\cdot N^2\cdot\frac{N}{(N-1)(N-2)},
\]
the last factor being the corresponding entry of the inverse of the Gram matrix $(N^{|p\vee q|})$ on the $5$ partitions. By centering this is the cumulant. For the square put the letter $Y_g^*$ with $g=(k,k)$ alone on one side of the cut. Its row contains the $(k-1)^2$ equal entries with $e+f=g$.
\end{proof}

Thus $M(K)\leq1/400$ forces $k=O(\sqrt N)$ for a square of side $k$, and at $k=[\alpha N]$ the third cumulant has cut norm at least of order $\alpha\sqrt N$. We do not know whether such squares still generate a copy of $\mathcal S_{2k^2}$, not even for $k=[\alpha\sqrt N]$ with $\alpha$ arbitrary.

\hypersetup{linkcolor=black,citecolor=black,urlcolor=black}

\end{document}